\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{placeins}

\hypersetup{
  pdftitle={Canonical Products and Minimal Divisor Completion for the Goodspeed Function},
  pdfauthor={Samuel A. Hambleton},
  pdfsubject={Canonical Products for the Goodspeed Function}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Canonical Products for the Goodspeed Function]{Canonical Products and Minimal Divisor Completion \\
for the Goodspeed Function
}

\author{Samuel A. Hambleton}

\date{06 December, 2026}



\begin{document}

\begin{abstract}
Let
\[
W(z)=\frac{\Gamma(z)+1}{z},
\qquad
G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\]
We investigate canonical products associated with a distinguished conjugate family of non-real zeros of the Goodspeed function accumulating at its essential singularity at the origin. Normalized inverse-phase coordinates yield an integer-indexed genus-two canonical product having precisely this divisor on a sufficiently small punctured disk, together with an explicit complementary Gamma factorization. We prove that every nonzero holomorphic function having exactly the prescribed divisor has infinite quadratic type, with maximum-modulus growth at least on the scale \(r^{-2}\log(1/r)\). Any finite-quadratic-type completion therefore requires additional zeros, whose second moments satisfy a compensating law
\[
\sum_{\substack{t\text{ additional}\\
                 1/R\le |t|<\varepsilon}}
m(t)t^2=-4\log R+O(1)
\qquad (R\to\infty),
\]
and whose counting function obeys the sharp constraint
\[
\limsup_{R\to\infty}\frac{N_{\mathrm{add}}(R)}{R^2}\ge 2.
\]
We establish optimal quadratic-type lower bounds of \(\pi\) for one canonical tail and \(2\pi\) for the conjugate pair. The Goodspeed function attains the latter bound, while an explicit rotated-product completion simultaneously attains minimum quadratic type and minimum additional zero density. Further constructions demonstrate nonuniqueness even under Schwarz symmetry and real positivity. Finally, we quantify the cancellation of logarithmically enhanced growth between reciprocal-Gamma factors and establish nontrivial monodromy of the individual local factors despite the single-valuedness of their product.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

On the regular domain
\(\Omega_G=\mathbb C\setminus\{0,-1,-2,\ldots\}\), consider
\[
W(z)=\frac{\Gamma(z)+1}{z},
\qquad
G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\]
For every integer \(n\ge2\),
\(W(n)=((n-1)!+1)/n\), so Wilson's theorem gives
\(G(n)=0\) if and only if \(n\) is prime. Since both summands are
nonnegative on the positive real axis, the complete positive real
zero set consists of \(1\) and the rational primes. The present
article concerns the complex-analytic structure of this function,
particularly the divisor accumulating at its isolated essential
singularity at zero.

The defining expression has historical antecedents.
Agno's 2011 MathOverflow question used the Wilson--Gamma
quotient in a trigonometric prime-detection construction
\cite{Agno2011}. A question posted by Georgi Guninski, under
the username joro, on 9 September 2013 contains an
addition explicitly dated 14 September 2014 displaying
exactly the sum $\pi^2 G(x)$ \cite{Guninski2013}.

A subsequent note by Georgi and Stefcho Guninski
\cite{Guninski2023} studied the same function, including
its complex extension, a numerical nonreal zero, and
the elementary $\pm i$ sine relation satisfied by its
complex zeros. Thus neither the defining expression,
its real prime-detection property, its complexification,
nor this elementary relation is claimed as original.

The present article instead develops branch-resolved
canonical products, explicit product comparisons,
exact-divisor growth obstructions, compensating
second-moment conditions, and sharp divisor-completion
constructions. We retain the terminology Goodspeed
function used in the subsequent investigation.

The earlier classification article
\cite[Section~3]{HambletonGoodspeed} constructs a canonical upper
Family \((-i)\) left tail, denoted here by \(\alpha_c\), together
with its conjugate. Its positive integer quasi-index \(c\) ranges
through all sufficiently large integers. As recalled in
Proposition~\ref{prop:canonical-left-tail},
\[
\begin{aligned}
\Re\alpha_c
&=c^{-1/2}+\frac{1-\gamma}{2c}+O(c^{-3/2}),\\
\Im\alpha_c
&=\frac{1}{2c^2}+O(c^{-5/2}),
\end{aligned}
\]
where \(\gamma\) is Euler's constant. These complex zeros approach
zero tangentially to the positive real axis, with
\(\Im\alpha_c\sim\frac12(\Re\alpha_c)^4\). Their quasi-indices are
distinct from the prime labels of the real zero set.

The two divisors lead to different canonical-product problems.
For the real prime divisor, the convergence of
\(\sum_p p^{-2}\) and the classical divergence of \(\sum_p p^{-1}\)
lead naturally to genus one. For the canonical complex tail,
\(\lvert\alpha_c\rvert\asymp c^{-1/2}\), and hence
\(\sum_c|\alpha_c|^2=\infty\) while
\(\sum_c|\alpha_c|^3<\infty\). The corresponding reciprocal
genus-two product, already constructed in
\cite[Theorem~3.18]{HambletonGoodspeed}, is
\[
P_0(z)=
\prod_{c\ge c_0}
E_2\left(\frac{\alpha_c}{z}\right)
E_2\left(\frac{\overline{\alpha_c}}{z}\right),
\qquad
E_2(u)=(1-u)\exp(u+u^2/2).
\]
Its convergence leaves a prescribed-divisor question:
can the canonical conjugate tail, by itself, support a holomorphic
function with the same finite quadratic growth scale as \(G\)?

Our first construction expresses this divisor directly through
the quasi-index. Locally at zero, set
\(A_0(z)=\pi^{-1}\operatorname{arsinh}(\sin\pi z)\), using the
branch normalized at zero, and \(h_\pm=W\pm iA_0\). Then \\
\(\pi^2G=\sin(\pi h_+)\sin(\pi h_-)\).
The normalized meromorphic square roots \(K_\pm\), characterized
by \(K_\pm^2=h_\pm\) and \(zK_\pm(z)\to1\), distinguish the
inverse branches of each phase level. With the classical
genus-two kernel
\[
J(w)=\prod_{c\ge1}E_2(w/\sqrt c),
\qquad
\mathcal C(z)=J(K_+(z))J(K_-(z)),
\]
Theorem~\ref{thm:branch-resolved-product} identifies the divisor of
\(\mathcal C\) on a sufficiently small full punctured disk as
exactly the canonical conjugate tail. It also gives an explicit
factorization \(G=\mathcal C\mathcal E\). The complement
\(\mathcal E\) is zero-free on a sufficiently small right
half-disk, but has zeros on the full punctured disk
(Corollary~\ref{cor:zero-free-right-complement}). After matching
the quasi-index cutoffs,
Theorem~\ref{thm:product-comparison} compares the phase-indexed
and reciprocal products by two explicit singular exponential
counterterms and a remainder holomorphic at zero.

For a holomorphic function on a full punctured disk, write
\[
M_U(r)=\max_{|z|=r}|U(z)|,
\qquad
\tau(U)=\limsup_{r\downarrow0}r^2\log M_U(r).
\]
Lemma~\ref{lem:canonical-product-growth} establishes
\[
\log M_{P_0}(r)
=2r^{-2}\log(1/r)+O(r^{-2}),
\]
with the same leading law for \(\mathcal C\). More substantially,
Theorem~\ref{thm:exact-divisor-growth} proves that every nonzero
holomorphic \(U\) having precisely the canonical conjugate-tail
divisor satisfies
\[
\lim_{r\downarrow0}
\frac{\log M_U(r)}{r^{-2}\log(1/r)}
\in\{2,+\infty\}.
\]
Consequently, no zero-free holomorphic modification of an
exact-divisor product can produce finite quadratic type
(Corollary~\ref{cor:no-finite-type-exact-divisor}).
Additional zeros are therefore analytically necessary for a
finite-type completion.

The required completion is constrained quantitatively. The
canonical paired second moment is \(4\log R+O(1)\) under the
radial cutoff \(|\alpha_c|\ge R^{-1}\).
For every finite-quadratic-type completion,
Theorem~\ref{thm:moment-cancellation} proves the compensating
complex identity
\[
\sum_{\substack{t\ {\rm additional}\\
                 1/R\le |t|<\varepsilon}}
m(t)t^2=-4\log R+O(1).
\]
Here the additional divisor is obtained by subtracting one copy
of each prescribed canonical zero; excess multiplicities remain
in that divisor. The outer circle is fixed inside the domain of
holomorphy and contains no zeros. Infinitely many additional
zeros must approach zero in the union of the sectors
\(|\Im t|>|\Re t|\). If \(N_{\mathrm{add}}(R)\) counts these
additional zeros in the displayed annulus with multiplicity,
Theorem~\ref{thm:additional-density} gives the necessary bound
\[
\limsup_{R\to\infty}
\frac{N_{\mathrm{add}}(R)}{R^2}\ge2.
\]

These obstructions are sharp.
Theorem~\ref{thm:sharp-tail-type} establishes the universal bounds
\(\tau(U)\ge\pi\) for one prescribed canonical upper tail and
\(\tau(U)\ge2\pi\) for the conjugate pair, without symmetry
assumptions. The Goodspeed function attains the latter bound:
\(\tau(G)=2\pi\)
(Proposition~\ref{prop:goodspeed-extremal-type}).
Theorem~\ref{thm:extremal-rotated-completion} constructs
\[
U_{\min}(z)=e^{i\pi/z^2}P_0(z)P_0(iz),
\qquad
\tau(U_{\min})=2\pi,
\qquad
N_{\mathrm{add}}(R)=2R^2+O(R).
\]
Thus minimum quadratic type and minimum additional density,
which are distinct extremal requirements, can be attained
simultaneously. A fourfold rotated product has minimum type,
Schwarz symmetry and positivity on a positive real interval,
but a complementary divisor different from that of \(G\)
(Proposition~\ref{prop:fourfold-nonuniqueness}). These conditions
therefore do not characterize \(G\) uniquely.

Finally, Euler's reflection formula decomposes \(G=\mathcal
T\mathcal R\) into the reciprocal-Gamma factors associated with
\(1-h_\pm\) and \(h_\pm\), respectively. Each factor has
logarithmic maximum modulus
\(4r^{-2}\log(1/r)+O(r^{-2})\)
(Theorem~\ref{thm:gamma-factor-growth}), whereas their product
satisfies
\(\log M_G(r)=2\pi r^{-2}+O(r^{-1})\).
Proposition~\ref{prop:directional-gamma-cancellation} explains the
cancellation of the leading logarithmic terms on appropriate
angular sectors. The local factors also have nontrivial
monodromy: a specified continuation loop transforms
\((h_+,h_-)\) into \((h_--1,h_++1)\)
(Theorem~\ref{thm:gamma-factor-monodromy}). The particular Gamma
factors consequently fail to continue individually as globally
single-valued factors, although their product remains
single-valued. This does not obstruct every possible global
factorization of \(G\).

Classical Hadamard, Lindel\"of, Carleman and Gamma-function methods
underlie these arguments. The focus is the prescribed complex
divisor and its completion; the integer quasi-index supplies no
multiplicative arithmetic, and no arithmetic Euler product or
prime-counting theorem is asserted. Sections~\ref{sec:local-phase}--\ref{sec:product-comparison} develop the
local geometry, branch-resolved product and comparison theorem. Sections~\ref{sec:exact-divisor-growth}--\ref{sec:divisor-completion} establish the growth obstruction and necessary completion conditions. Section~\ref{sec:extremal-completions} supplies sharp constructions
and nonuniqueness, and Section~\ref{sec:gamma-cancellation} treats Gamma-factor cancellation
and the limitations of global continuation.
 
\section{Canonical left-tail geometry and local phase coordinates}
\label{sec:local-phase}

The local phase coordinates introduced below separate the canonical conjugate
left tail from the other branches of the zero divisor near the origin.
Their normalization will subsequently allow the canonical divisor to be
specified by its integer quasi-index, without first enumerating its complex
zero locations.

Retain
\[
W(z)=\frac{\Gamma(z)+1}{z},
\qquad
G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\]
Write \(D_r=\{z:|z|<r\}\).  On a sufficiently small disk about the origin,
define
\begin{equation}
\label{eq:local-phase-definitions}
A_0(z)=\frac{1}{\pi}\operatorname{arsinh}(\sin\pi z),
\qquad
h_\pm(z)=W(z)\pm iA_0(z),
\end{equation}
where \(\operatorname{arsinh}\) is the holomorphic inverse of \(\sinh\) at
zero, normalized by
\[
\operatorname{arsinh}(0)=0,
\qquad
\operatorname{arsinh}'(0)=1.
\]
Thus \(A_0\) is an odd holomorphic germ with real Taylor coefficients, and
\[
A_0(z)=z+O(z^3),
\qquad
\sinh(\pi A_0(z))=\sin(\pi z).
\]
Consequently,
\begin{equation}
\label{eq:local-phase-factorization}
\begin{aligned}
\sin(\pi h_+(z))\sin(\pi h_-(z))
&=\sin^2(\pi W(z))+\sinh^2(\pi A_0(z))\\
&=\pi^2G(z).
\end{aligned}
\end{equation}
All these constructions are local.  No globally single-valued continuation
of \(A_0\) is required.

The Laurent expansion at the origin is
\begin{equation}
\label{eq:local-wilson-laurent}
W(z)=z^{-2}+bz^{-1}+w_0+w_1z+O(z^2),
\qquad b=1-\gamma>0,
\end{equation}
where \(\gamma\) is Euler's constant and \(w_0,w_1\) are real.
In particular, \(z^2h_\pm(z)\) extends holomorphically across zero with
value \(1\).  Using the holomorphic square roots normalized to take the
value \(1\) there, put
\begin{equation}
\label{eq:normalized-local-coordinates}
v_\pm(z)=\frac{z}{\sqrt{z^2h_\pm(z)}},
\qquad
K_\pm(z)=\frac{1}{v_\pm(z)}
        =\frac{\sqrt{z^2h_\pm(z)}}{z}.
\end{equation}
The functions \(v_\pm\) extend holomorphically to zero, whereas \(K_\pm\)
have simple poles there.  The normalization is equivalently
\[
v_\pm(z)/z\longrightarrow1,
\qquad
zK_\pm(z)\longrightarrow1.
\]
Although \(K_\pm^2=h_\pm\), the notation \(\sqrt{h_\pm}\) alone would not
specify the sign of this meromorphic square root.

\begin{lemma}[Normalized inverse-phase germs]
\label{lem:local-inverse-phase}
On a sufficiently small disk \(D_{\varepsilon_*}\), the functions
\(v_\pm\) are conformal and satisfy
\[
v_\pm(0)=0,
\qquad
v_\pm'(0)=1,
\qquad
h_\pm(z)=v_\pm(z)^{-2}\quad(z\ne0).
\]
They have holomorphic inverse germs \(z_\pm(v)\), represented on a common
disk \(D_\delta\), with
\begin{equation}
\label{eq:inverse-phase-expansion}
z_\pm(v)
=v+\frac b2v^2+c_2v^3+
  \left(c_3\pm\frac i2\right)v^4+O(v^5),
\end{equation}
where
\begin{equation}
\label{eq:inverse-phase-real-coefficients}
c_2=\frac{b^2}{8}+\frac{w_0}{2},
\qquad
c_3=\frac{bw_0+w_1}{2}.
\end{equation}
Moreover,
\begin{equation}
\label{eq:inverse-phase-conjugation}
z_-(\overline v)=\overline{z_+(v)}.
\end{equation}
\end{lemma}

\begin{proof}
The normalized square roots in
\eqref{eq:normalized-local-coordinates} exist after restricting the disk,
since \(z^2h_\pm(z)\) is holomorphic and takes the nonzero value \(1\) at
zero.  It follows directly that
\[
v_\pm(z)=z+O(z^2).
\]
The holomorphic inverse-function theorem therefore gives conformal
representatives on a common sufficiently small disk and inverse germs on
a common disk \(D_\delta\).  The identity \(h_\pm=v_\pm^{-2}\) follows from
their definition.

Since \(A_0(z)=z+O(z^3)\), equation
\eqref{eq:local-wilson-laurent} gives
\[
z^2h_\pm(z)
=1+bz+w_0z^2+(w_1\pm i)z^3+O(z^4).
\]
The inverse relation consequently takes the form
\begin{equation}
\label{eq:inverse-phase-coefficient-equation}
z_\pm(v)^2
=v^2\left(
1+bz_\pm(v)+w_0z_\pm(v)^2
 +(w_1\pm i)z_\pm(v)^3+O(z_\pm(v)^4)
\right).
\end{equation}
Write
\[
z_\pm(v)=v+a_2v^2+a_3v^3+a_4v^4+O(v^5).
\]
Comparison of the coefficients of \(v^3,v^4,v^5\) in
\eqref{eq:inverse-phase-coefficient-equation} yields
\[
2a_2=b,
\qquad
2a_3+a_2^2=ba_2+w_0,
\qquad
2a_4+2a_2a_3=ba_3+2w_0a_2+w_1\pm i.
\]
These identities give
\eqref{eq:inverse-phase-expansion} and
\eqref{eq:inverse-phase-real-coefficients}.

Finally, the real coefficients of \(W\) and \(A_0\) imply
\[
h_-(\overline z)=\overline{h_+(z)}.
\]
The normalized square roots therefore satisfy the corresponding
conjugation identity, as do \(v_\pm\).  Uniqueness of their inverse germs
proves \eqref{eq:inverse-phase-conjugation}.
\end{proof}

\begin{proposition}[The canonical conjugate tail]
\label{prop:canonical-left-tail}
For every sufficiently large positive integer \(c\), define
\begin{equation}
\label{eq:canonical-left-tail-definition}
\alpha_c=z_+(c^{-1/2}).
\end{equation}
Then
\begin{equation}
\label{eq:canonical-phase-integerization}
h_+(\alpha_c)=c,
\qquad
h_-(\overline{\alpha_c})=c.
\end{equation}
These are non-real zeros of \(G\), with \(\alpha_c\) in the upper right
quadrant, and
\begin{equation}
\label{eq:canonical-left-tail-asymptotics}
\begin{aligned}
\Re\alpha_c
&=c^{-1/2}+\frac{1-\gamma}{2c}+O(c^{-3/2}),\\
\Im\alpha_c
&=\frac{1}{2c^2}+O(c^{-5/2}).
\end{aligned}
\end{equation}
In particular,
\begin{equation}
\label{eq:canonical-quartic-cusp}
\Im\alpha_c\sim\frac12(\Re\alpha_c)^4.
\end{equation}

The sequence \((\alpha_c)\) is the canonical upper Family~\((-i)\)
left tail constructed in \cite[Section~3]{HambletonGoodspeed}.  In the
TUCKE notation of that paper,
\begin{equation}
\label{eq:canonical-tucke-state}
\Psi(\alpha_c)=\bigl(1,-i,c,0,(-1)^{c+1}\bigr).
\end{equation}
Its intrinsic sine-sheet signs satisfy
\begin{equation}
\label{eq:canonical-alternating-sheets}
S(\alpha_c)=(-1)^{c+1}i,
\qquad
S(z)=\frac{\sin(\pi W(z))}{\sin(\pi z)}.
\end{equation}
\end{proposition}

\begin{proof}
For \(t=c^{-1/2}\) in the inverse disk,
\[
v_+(z_+(t))=t,
\]
so \(h_+(\alpha_c)=t^{-2}=c\).  Conjugation gives the second identity in
\eqref{eq:canonical-phase-integerization}, and
\eqref{eq:local-phase-factorization} shows that both points are zeros of
\(G\).

For positive real \(t\), the coefficients \(b,c_2,c_3\) in
\eqref{eq:inverse-phase-expansion} are real.  Hence
\[
\Re z_+(t)=t+\frac b2t^2+O(t^3),
\qquad
\Im z_+(t)=\frac12t^4+O(t^5).
\]
These expressions prove the quadrant assertion and
\eqref{eq:canonical-left-tail-asymptotics}.  Since
\(\Re\alpha_c\sim c^{-1/2}\), they also prove
\eqref{eq:canonical-quartic-cusp}.

To identify the sequence with the previously constructed canonical tail,
let \(z_c^+\) denote the zeros obtained from the canonical real minima in \cite[Theorem~3.1]{HambletonGoodspeed}. Proposition~3.6 and
Theorem~3.7 of that paper establish
\[
h_+(z_c^+)=c,
\qquad
c^{1/2}z_c^+\longrightarrow1.
\]
Thus
\[
v_+(z_c^+)^2=c^{-1},
\qquad
\frac{v_+(z_c^+)}{c^{-1/2}}\longrightarrow1.
\]
For all sufficiently large \(c\), the square-root sign is therefore
positive, and inverse uniqueness gives
\[
z_c^+=z_+(c^{-1/2})=\alpha_c.
\]
The canonical Family assignment and
\eqref{eq:canonical-tucke-state} are consequently those already
established in that paper.  Here \(\Psi\) denotes its TUCKE coordinate:
the entries record the half-plane sign, original Family, quasi-index,
location index and intrinsic sine-sheet sign.

The sheet sign can also be obtained directly.  Equation
\eqref{eq:canonical-phase-integerization} gives
\[
W(\alpha_c)-c=-iA_0(\alpha_c).
\]
It follows that
\[
\begin{aligned}
\sin(\pi W(\alpha_c))
&=(-1)^c\sin(-i\pi A_0(\alpha_c))\\
&=(-1)^{c+1}i\sinh(\pi A_0(\alpha_c))\\
&=(-1)^{c+1}i\sin(\pi\alpha_c).
\end{aligned}
\]
For large \(c\), the denominator is nonzero, proving
\eqref{eq:canonical-alternating-sheets}.  In particular, the fixed original
Family label \((-i)\) is distinct from the alternating sine-sheet sign.
\end{proof}

\begin{proposition}[Complete local branch separation]
\label{prop:local-branch-separation}
After restricting the neighbourhoods in
Lemma~\ref{lem:local-inverse-phase} if necessary, the following statements
hold.

For every sufficiently large positive integer \(c\), the solutions in the
fixed inverse neighbourhood of
\[
h_+(z)=c
\quad\hbox{or}\quad
h_-(z)=c
\]
are precisely
\begin{equation}
\label{eq:positive-phase-branches}
z_+(c^{-1/2}),\quad z_+(-c^{-1/2}),\quad
z_-(c^{-1/2}),\quad z_-(-c^{-1/2}).
\end{equation}
The positive inverse roots are
\[
z_+(c^{-1/2})=\alpha_c,
\qquad
z_-(c^{-1/2})=\overline{\alpha_c},
\]
whereas the two negative inverse roots lie in the left half-plane.

Similarly, the solutions of \(h_+(z)=-c\) or \(h_-(z)=-c\) in that
neighbourhood are precisely
\begin{equation}
\label{eq:negative-phase-branches}
z_+(ic^{-1/2}),\quad z_+(-ic^{-1/2}),\quad
z_-(ic^{-1/2}),\quad z_-(-ic^{-1/2}).
\end{equation}
All four lie in the left half-plane; for either choice of phase and
either choice of inverse root,
\begin{equation}
\label{eq:negative-target-real-parts}
\Re z_\pm(\pm ic^{-1/2})
=-\frac{1-\gamma}{2c}+O(c^{-3/2})<0.
\end{equation}

Every sufficiently small nonzero zero of \(G\) is one of the points in
\eqref{eq:positive-phase-branches} or
\eqref{eq:negative-phase-branches}, for a sufficiently large positive
integer \(c\).  All such zeros are simple, and the two sine factors in
\eqref{eq:local-phase-factorization} have no common zeros there.

In particular, there exist \(\varepsilon>0\) and an integer \(C\) such
that, with
\[
D_\varepsilon^+
=\{z:0<|z|<\varepsilon,\ \Re z>0\},
\]
one has
\begin{equation}
\label{eq:right-half-disk-canonical-divisor}
\{z\in D_\varepsilon^+:G(z)=0\}
=\{\alpha_c,\overline{\alpha_c}:c\ge C\},
\end{equation}
each zero having multiplicity one.
\end{proposition}

\begin{proof}
Choose the fixed disk \(D_{\varepsilon_*}\) so that both \(v_\pm\) are
conformal there, their images contain a common disk \(D_\delta\), and
\[
0<|2iA_0(z)|<1
\qquad(0<|z|<\varepsilon_*).
\]
The last condition is possible because \(A_0(z)/z\to1\).

The identity \(h_\pm=v_\pm^{-2}\) shows that \(h_\pm(z)=c\) is equivalent
to
\[
v_\pm(z)=c^{-1/2}
\quad\hbox{or}\quad
v_\pm(z)=-c^{-1/2}.
\]
For sufficiently large \(c\), both values belong to \(D_\delta\).
Conformality gives exactly the solutions listed in
\eqref{eq:positive-phase-branches}, with no others in
\(D_{\varepsilon_*}\).  Conjugation identifies the positive inverse
roots with the canonical pair.  Writing \(t=c^{-1/2}>0\), the inverse
expansion gives
\[
\Re z_\pm(-t)=-t+O(t^2)<0.
\]

For a negative target, \(h_\pm(z)=-c\) is instead equivalent to
\(v_\pm(z)=\pm it\), proving
\eqref{eq:negative-phase-branches}.  Since
\[
z_\pm(v)=v+\frac b2v^2+c_2v^3+O(v^4),
\qquad b,c_2\in\mathbb R,
\]
substitution of \(v=\pm it\) yields
\[
\Re z_\pm(\pm it)=-\frac b2t^2+O(t^4).
\]
This proves the stated estimate
\eqref{eq:negative-target-real-parts}, and its strict negativity follows
from \(b>0\).

Suppose that both sine factors in
\eqref{eq:local-phase-factorization} vanish at a point of the punctured
disk.  Then \(h_+(z)\) and \(h_-(z)\) are integers, so their difference
\[
h_+(z)-h_-(z)=2iA_0(z)
\]
is an integer of modulus less than \(1\).  It must therefore vanish,
contrary to the choice of the disk.  Thus the factors have no common
zeros.  Moreover,
\[
h_\pm'(z)=-2v_\pm'(z)v_\pm(z)^{-3}\ne0
\qquad(0<|z|<\varepsilon_*).
\]
At an integer preimage the derivative of \(\sin(\pi h_\pm)\) is
\(\pi h_\pm'\cos(\pi h_\pm)\ne0\).  The other factor is nonzero, so the
corresponding zero of \(G\) is simple.

It remains to verify exhaustion.  By
\eqref{eq:local-wilson-laurent},
\[
|h_\pm(z)|\longrightarrow\infty
\qquad(z\longrightarrow0).
\]
After choosing a smaller punctured disk, every zero of \(G\) in it
therefore has exactly one integer phase label of sufficiently large
absolute value.  The preceding inverse-coordinate argument places it
among the listed positive- or negative-target branches.  When a smaller
disk is used, only listed points actually lying in that disk are
retained.  The branch-location estimates show that its right half
contains precisely the canonical conjugate points.

Finally, for positive real \(t\) sufficiently small,
\[
|z_+(t)|=t+O(t^2),
\qquad
\frac{d}{dt}|z_+(t)|=1+O(t)>0.
\]
Indeed, write \(z_+(t)=tB(t)\), where \(B\) is holomorphic and
\(B(0)=1\); then \(|B(t)|\) is real analytic near \(t=0\).
Consequently \(|\alpha_c|\) is strictly decreasing for all sufficiently
large \(c\).  Choose a sufficiently large \(C\) and a radius
\[
|\alpha_C|<\varepsilon<|\alpha_{C-1}|
\]
inside the preceding exhaustion neighbourhood.  This selects exactly
the suffix \(c\ge C\) in the right half-disk and proves
\eqref{eq:right-half-disk-canonical-divisor}.
\end{proof}

The full punctured-disk divisor thus contains additional positive- and
negative-target branches, whereas its sufficiently small right half-disk
contains exactly the canonical conjugate tail.  The normalized coordinates
\(K_\pm\) distinguish the positive inverse roots from these other
branches.  This distinction provides the local geometry needed for a
product indexed directly by the quasi-index \(c\).

\section{A branch-resolved canonical product}
\label{sec:branch-product}

The normalized coordinates of Section~\ref{sec:local-phase} distinguish
the two inverse roots of each positive integer phase target.  We now
combine these coordinates with a universal canonical product to select
exactly the canonical conjugate tail.  The resulting construction uses
the quasi-index \(c\) directly, rather than a preliminary enumeration of
the zero locations.

Put
\begin{equation}
\label{eq:primary-factors-branch-product}
E_1(u)=(1-u)e^u,
\qquad
E_2(u)=(1-u)\exp\left(u+\frac{u^2}{2}\right),
\end{equation}
and define
\begin{equation}
\label{eq:universal-kernel}
J(w)=\prod_{c=1}^{\infty}E_2\left(\frac{w}{\sqrt c}\right),
\end{equation}
where \(\sqrt c\) denotes the positive real square root.

\begin{lemma}[The universal kernel]
\label{lem:universal-kernel}
The product \eqref{eq:universal-kernel} converges absolutely and normally
on compact subsets of \(\mathbb C\).  It defines an entire function whose
zeros are precisely \(\sqrt c\), \(c=1,2,\ldots\), each with multiplicity
one.  Genus two is the smallest fixed genus giving absolute convergence
for these individual canonical factors.

The kernel satisfies
\begin{equation}
\label{eq:kernel-normalization}
J(0)=1,
\qquad
J'(0)=J''(0)=0.
\end{equation}
On \(|w|<1\), its holomorphic logarithm normalized by
\(\log J(0)=0\) is
\begin{equation}
\label{eq:kernel-logarithmic-expansion}
\log J(w)
=-\sum_{m=3}^{\infty}\frac{\zeta(m/2)}{m}w^m.
\end{equation}
Moreover, the following identity holds throughout \(\mathbb C\):
\begin{equation}
\label{eq:kernel-reflection}
J(w)J(-w)=\frac{e^{\gamma w^2}}{\Gamma(1-w^2)}.
\end{equation}
Here and below, a reciprocal Gamma function is understood as its entire
extension.
\end{lemma}

\begin{proof}
For \(|u|<1\), the logarithm normalized at zero satisfies
\[
\log E_2(u)=-\sum_{m=3}^{\infty}\frac{u^m}{m}.
\]
In particular, for \(|u|\le\frac12\),
\begin{equation}
\label{eq:primary-factor-log-bound}
|\log E_2(u)|
\le \frac{|u|^3}{3(1-|u|)}
\le \frac23|u|^3.
\end{equation}
It follows also that
\[
|E_2(u)-1|\le C|u|^3
\qquad\left(|u|\le\frac12\right)
\]
for an absolute constant \(C\).

Fix \(R>0\).  For \(c>4R^2\), these estimates apply uniformly on
\(|w|\le R\), and
\[
\sum_{c>4R^2}
\sup_{|w|\le R}
\left|E_2\left(\frac{w}{\sqrt c}\right)-1\right|
\le CR^3\sum_{c>4R^2}c^{-3/2}<\infty.
\]
Thus the product converges absolutely and normally on every compact
subset of \(\mathbb C\), and its limit is entire.  In a neighbourhood of
any fixed point, a sufficiently late product tail has a convergent
holomorphic logarithm and is therefore zero-free.  The zeros of \(J\)
are consequently exactly those of its individual factors.  At
\(w=\sqrt c\), precisely one factor vanishes, and its zero is simple.

For comparison, at any fixed \(w\ne0\),
\[
E_1\left(\frac{w}{\sqrt c}\right)-1
=-\frac{w^2}{2c}+O_w(c^{-3/2}).
\]
The corresponding absolute convergence sum therefore diverges.
The genus-zero factors \(1-w/\sqrt c\) likewise fail absolute
convergence.  Together with \(\sum_c c^{-3/2}<\infty\), this proves the
minimality assertion for the usual fixed-genus construction.

For \(|w|<1\),
\[
\sum_{c=1}^{\infty}\sum_{m=3}^{\infty}
\frac{|w|^m}{m c^{m/2}}
\le
\zeta(3/2)\sum_{m=3}^{\infty}\frac{|w|^m}{m}<\infty.
\]
The same estimate is uniform on each smaller closed disk.  We may
therefore sum the normalized logarithms and interchange the two sums,
obtaining \eqref{eq:kernel-logarithmic-expansion}.  Its first term has
degree three, which proves \eqref{eq:kernel-normalization}.

Finally, direct multiplication gives
\[
E_2(u)E_2(-u)
=(1-u^2)e^{u^2}
=E_1(u^2).
\]
Pairing finite products and then passing to their normally convergent
limits yields
\[
J(w)J(-w)
=\prod_{c=1}^{\infty}E_1\left(\frac{w^2}{c}\right).
\]
Euler's reciprocal Gamma product, in the form
\[
\frac{1}{\Gamma(1-\xi)}
=e^{-\gamma\xi}
 \prod_{c=1}^{\infty}E_1\left(\frac{\xi}{c}\right),
\]
now proves \eqref{eq:kernel-reflection}.  These are identities of entire
functions, so they include the zeros of either side. The reciprocal Gamma product is the classical formula
recorded in \cite[Sections 5.5(i) and 5.8]{DLMF}.
\end{proof}

Retain the normalized meromorphic functions \(K_\pm\) of
\eqref{eq:normalized-local-coordinates}, and set
\begin{equation}
\label{eq:branch-resolved-products}
\mathcal C(z)=J(K_+(z))J(K_-(z)),
\qquad
\mathcal D(z)=J(-K_+(z))J(-K_-(z)).
\end{equation}
Thus, for example,
\begin{equation}
\label{eq:canonical-phase-indexed-product}
\mathcal C(z)
=\prod_{c=1}^{\infty}
 E_2\left(\frac{K_+(z)}{\sqrt c}\right)
 E_2\left(\frac{K_-(z)}{\sqrt c}\right).
\end{equation}
The normalization of \(K_\pm\), rather than an unspecified choice of
square root of \(h_\pm\), is essential in this definition.

For the complementary factorization, introduce
\begin{equation}
\label{eq:unsplit-gamma-factors}
\mathcal T(z)
=\frac{1}{\Gamma(1-h_+(z))\Gamma(1-h_-(z))},
\qquad
\mathcal R(z)
=\frac{1}{\Gamma(h_+(z))\Gamma(h_-(z))}.
\end{equation}
Both functions are holomorphic wherever the local phase coordinates
are defined away from zero.  Euler's reflection formula, written as
the identity of entire functions
\[
\frac{1}{\Gamma(u)}\frac{1}{\Gamma(1-u)}
=\frac{\sin(\pi u)}{\pi},
\]
and \eqref{eq:local-phase-factorization} give
\begin{equation}
\label{eq:unsplit-gamma-factorization}
G(z)=\mathcal T(z)\mathcal R(z).
\end{equation}
In particular, this identity holds at integer phase targets
as well as away from them; see
\cite[Section 5.5(ii)]{DLMF}.

\begin{theorem}[Branch-resolved canonical product and explicit complement]
\label{thm:branch-resolved-product}
There exist \(\varepsilon>0\) and an integer \(c_0\) such that, on the
full punctured disk
\[
D_\varepsilon^*=D_\varepsilon\setminus\{0\},
\]
the following statements hold.

\begin{enumerate}
\item
The products defining \(\mathcal C\) and \(\mathcal D\) converge
absolutely and normally on compact subsets of \(D_\varepsilon^*\).
Both functions are single-valued and holomorphic there.

\item
The zeros of \(\mathcal C\) are precisely
\[
\alpha_c,\quad \overline{\alpha_c},
\qquad c\ge c_0,
\]
and every zero is simple.  Thus \(\mathcal C\) has exactly the canonical
conjugate-tail divisor on the full punctured disk.

\item
The zeros of \(\mathcal D\) are precisely the negative inverse-root
solutions
\[
z_+(-c^{-1/2}),
\qquad
z_-(-c^{-1/2})
\]
that lie in \(D_\varepsilon^*\).  All their labels are sufficiently
large, all these zeros are simple, and they lie in the left half-plane.
The zero sets of \(\mathcal C\) and \(\mathcal D\) are disjoint.

\item
One has the holomorphic identities
\begin{equation}
\label{eq:resolved-positive-target-factor}
\mathcal T(z)
=e^{-2\gamma W(z)}\mathcal C(z)\mathcal D(z)
\end{equation}
and
\begin{equation}
\label{eq:branch-resolved-factorization}
G(z)=\mathcal C(z)\mathcal E(z),
\end{equation}
where the complementary factor is explicitly
\begin{equation}
\label{eq:explicit-complementary-factor}
\begin{aligned}
\mathcal E(z)
&=e^{-2\gamma W(z)}\mathcal D(z)\mathcal R(z)\\
&=
\frac{
e^{-2\gamma W(z)}J(-K_+(z))J(-K_-(z))
}{
\Gamma(h_+(z))\Gamma(h_-(z))
}.
\end{aligned}
\end{equation}
The function \(\mathcal E\) is holomorphic on \(D_\varepsilon^*\).
Its zeros consist exactly of the zeros of \(\mathcal D\) and the
negative-target branches
\[
z_\pm(ic^{-1/2}),
\qquad
z_\pm(-ic^{-1/2})
\]
lying in that disk.  These complementary zeros are simple and lie
strictly in the left half-plane.
\end{enumerate}

For the complementary branches, only points actually lying in
\(D_\varepsilon^*\) are included; a common initial label for all such
branches is not asserted.
\end{theorem}

\begin{proof}
Work first in a sufficiently small inverse neighbourhood from
Lemma~\ref{lem:local-inverse-phase} and
Proposition~\ref{prop:local-branch-separation}.  Restrict it further so
that every integer value attained by either \(h_\pm\) has sufficiently
large absolute value for the branch-separation conclusions to apply.
This is possible because \(|h_\pm(z)|\to\infty\) as \(z\to0\).
In particular, neither phase assumes the value zero in the chosen
punctured disk.

Let \(Q\) be a compact subset of this disk.  The functions \(K_\pm\)
are bounded on \(Q\); choose \(M\ge1\) bounding both moduli there.
For \(c>4M^2\), the estimates in the proof of
Lemma~\ref{lem:universal-kernel} give, for either sign of either
coordinate,
\[
\sup_{z\in Q}
\left|
E_2\left(\frac{\pm K_\pm(z)}{\sqrt c}\right)-1
\right|
\le CM^3c^{-3/2}.
\]
The summable majorant proves absolute normal convergence of all four
pulled-back products.  Their factors are single-valued and holomorphic
on the punctured disk, so the same is true of \(\mathcal C\) and
\(\mathcal D\).

By Lemma~\ref{lem:universal-kernel},
\[
J(K_\pm(z))=0
\quad\Longleftrightarrow\quad
K_\pm(z)=\sqrt c
\quad\Longleftrightarrow\quad
v_\pm(z)=c^{-1/2}
\]
for some positive integer \(c\).  Local inverse uniqueness therefore
selects exactly
\[
z=z_\pm(c^{-1/2}).
\]
Proposition~\ref{prop:canonical-left-tail} identifies these points with
\(\alpha_c\) and \(\overline{\alpha_c}\).  In particular, no negative
inverse-root branch is selected by \(\mathcal C\), even when the full
punctured disk is considered.

Similarly,
\[
J(-K_\pm(z))=0
\quad\Longleftrightarrow\quad
K_\pm(z)=-\sqrt c
\quad\Longleftrightarrow\quad
z=z_\pm(-c^{-1/2}).
\]
These are precisely the other positive-target branches, and
Proposition~\ref{prop:local-branch-separation} places them in the left
half-plane for all sufficiently large \(c\).

For multiplicities, conformality gives
\[
K_\pm'(z)=-\frac{v_\pm'(z)}{v_\pm(z)^2}\ne0.
\]
Thus each pulled-back zero of \(J\) is simple.  Within one phase, the
conditions \(K_\pm=\sqrt c\) and \(K_\pm=-\sqrt d\) cannot hold
simultaneously for positive integers \(c,d\).  Across the two phases,
a common zero would make both \(h_+\) and \(h_-\) integers, which is
excluded by Proposition~\ref{prop:local-branch-separation}.
Consequently the indicated zeros remain simple in the products, and
the zero sets of \(\mathcal C\) and \(\mathcal D\) are disjoint.

The radius may now be chosen so that the canonical points retained in
the disk form exactly a suffix \(c\ge c_0\).  Indeed, the proof of
Proposition~\ref{prop:local-branch-separation} shows that
\(|\alpha_c|\) is eventually strictly decreasing.  Choosing the radius
between two successive canonical moduli, inside the neighbourhood
already fixed, gives the asserted full-disk divisor of \(\mathcal C\).
Although the universal product begins at \(c=1\), only this sufficiently
late suffix contributes zeros inside the chosen disk.

Apply \eqref{eq:kernel-reflection} to each normalized coordinate.
Since \(K_\pm^2=h_\pm\),
\[
\begin{aligned}
\mathcal C(z)\mathcal D(z)
&=
\frac{e^{\gamma h_+(z)}}{\Gamma(1-h_+(z))}
\frac{e^{\gamma h_-(z)}}{\Gamma(1-h_-(z))}\\
&=e^{2\gamma W(z)}\mathcal T(z).
\end{aligned}
\]
This proves \eqref{eq:resolved-positive-target-factor}.
Multiplication by \(\mathcal R\), followed by
\eqref{eq:unsplit-gamma-factorization}, proves
\eqref{eq:branch-resolved-factorization} and
\eqref{eq:explicit-complementary-factor}.
Only identities of holomorphic functions and multiplication by a
nonvanishing exponential have been used; no division by a
zero-containing factor is involved.

Finally, the entire reciprocal Gamma function has simple zeros
precisely at the nonpositive integers.  Since the target zero has
already been excluded, the zeros of \(\mathcal R\) occur exactly when
\[
h_\pm(z)=-c,
\qquad c\in\mathbb N.
\]
They are the four negative-target inverse branches listed in the
statement.  Their simplicity follows from \(h_\pm'(z)\ne0\), and
their left-half-plane location follows from
Proposition~\ref{prop:local-branch-separation}.

No zero of \(\mathcal R\) can also be a zero of \(\mathcal C\) or
\(\mathcal D\): within one phase the target signs are incompatible,
and across phases simultaneous integer values are excluded.
The exponential in \eqref{eq:explicit-complementary-factor} never
vanishes.  Hence the divisor of \(\mathcal E\) is exactly the disjoint
union of the stated complementary divisors, with all multiplicities
equal to one.
\end{proof}

\begin{corollary}[Zero-free right-hand complement]
\label{cor:zero-free-right-complement}
For a sufficiently small \(\varepsilon>0\), the factor
\(\mathcal E\) is zero-free on
\[
D_\varepsilon^+
=\{z:0<|z|<\varepsilon,\ \Re z>0\}.
\]
Thus \(G\) and \(\mathcal C\) have the same zero divisor there.
The complement is not zero-free on the full punctured disk.
\end{corollary}

\begin{proof}
Every complementary zero described in
Theorem~\ref{thm:branch-resolved-product} lies strictly in the left
half-plane.  This proves zero-freeness on \(D_\varepsilon^+\), and
\eqref{eq:branch-resolved-factorization} then gives equality of the
right-hand divisors.  On the other hand, the zeros
\(z_\pm(-c^{-1/2})\) of \(\mathcal D\), and hence of \(\mathcal E\),
approach zero as \(c\to\infty\).  Every sufficiently small full
punctured disk therefore contains complementary zeros.
\end{proof}

The universal kernel has a normalization independent of the Goodspeed
coordinates.  The following proposition specifies its scope.

\begin{proposition}[Uniqueness of the normalized kernel]
\label{prop:kernel-uniqueness}
The function \(J\) has order two.  Among entire functions of order at
most two, it is uniquely characterized by simple zeros precisely at
\(\sqrt c\), \(c=1,2,\ldots\), and the conditions
\[
J(0)=1,
\qquad
J'(0)=J''(0)=0.
\]
\end{proposition}

\begin{proof}
We first establish the order bound needed for Hadamard factorization.
Let
\[
M_J(r)=\max_{|w|=r}|J(w)|,
\qquad
\ell=\lceil4r^2\rceil,
\qquad r\ge1.
\]
For \(c\le\ell\) and \(|w|\le r\),
\[
\begin{aligned}
\log\left|E_2\left(\frac{w}{\sqrt c}\right)\right|
&\le
\log\left(1+\frac r{\sqrt c}\right)
+\frac r{\sqrt c}+\frac{r^2}{2c}\\
&\le
\frac{2r}{\sqrt c}+\frac{r^2}{2c}.
\end{aligned}
\]
Summing these upper bounds gives \(O(r^2\log(2+r))\).
For \(c>\ell\), \eqref{eq:primary-factor-log-bound} gives
\[
\sum_{c>\ell}
\left|\log E_2\left(\frac{w}{\sqrt c}\right)\right|
\le
\frac23r^3\sum_{c>\ell}c^{-3/2}
=O(r^2).
\]
Consequently,
\begin{equation}
\label{eq:kernel-order-upper-bound}
\log M_J(r)=O(r^2\log(2+r)),
\end{equation}
so \(J\) has order at most two.

Conversely, \(J(0)=1\) and its prescribed zeros give, by Jensen's
formula,
\[
\log M_J(2r)\ge \lfloor r^2\rfloor\log2
\qquad(r\ge1).
\]
Indeed, each zero in the closed disk \(|w|\le r\) contributes at least
\(\log2\) to the Jensen sum at radius \(2r\).  If necessary, apply the
formula at slightly larger radii and pass to the limit.
This lower bound proves that the order is exactly two.

Now let \(H\) be an entire function of order at most two with the stated
simple zeros and normalizations. 
Hadamard's factorization theorem
\cite[Chapter XI]{Conway} gives
\[
H(w)=e^{a_2w^2+a_1w+a_0}J(w),
\]
where \(a_0,a_1,a_2\in\mathbb C\).  Here the canonical product has
genus two, as established in Lemma~\ref{lem:universal-kernel}, and the
polynomial exponent has degree at most two.

Evaluation at zero gives \(e^{a_0}=1\).  Using
\eqref{eq:kernel-normalization}, the first derivative at zero then
gives \(a_1=0\), and the second gives \(2a_2=0\).
Thus \(H=J\), as required.
\end{proof}

This uniqueness concerns the universal entire kernel under an order
bound and three normalizations.  It does not imply uniqueness of
arbitrary factorizations of \(G\): for any holomorphic function \(H\)
on the punctured disk, replacing
\[
(\mathcal C,\mathcal E)
\quad\hbox{by}\quad
(e^H\mathcal C,e^{-H}\mathcal E)
\]
preserves their product and their respective divisors.

The construction nevertheless supplies a distinguished local
factorization: the normalized phase roots resolve the inverse branches,
the universal kernel fixes a product normalization, and
\eqref{eq:explicit-complementary-factor} gives the complement explicitly.
Its index \(c\) is the canonical TUCKE quasi-index, but no multiplicative
arithmetic structure is asserted; this is not an arithmetic Euler
product.  Nor is global continuation of the local phase branches
claimed.

In Section~\ref{sec:product-comparison} we compare this phase-indexed construction with the
reciprocal product over the canonical zero locations,
\[
P_0(z)=
\prod_{c\ge c_0}
E_2\left(\frac{\alpha_c}{z}\right)
E_2\left(\frac{\overline{\alpha_c}}{z}\right),
\]
keeping track of the finite initial factors when the two constructions
are restricted to the same canonical tail.

\section{Comparison with the reciprocal canonical product}
\label{sec:product-comparison}

The reciprocal canonical product constructed in
\cite[Theorem 3.18]{HambletonGoodspeed} uses the locations
of the canonical zeros. The phase-indexed construction
of Section 3 instead uses their normalized integer
targets. We compare these normalizations explicitly.

Fix a sufficiently large integer \(c_0\), and put
\begin{align}
P_0(z)
&=\prod_{c\ge c_0}
E_2\left(\frac{\alpha_c}{z}\right)
E_2\left(\frac{\overline{\alpha_c}}{z}\right),
\label{eq:reciprocal-tail-product}\\
\mathcal C_{c_0}(z)
&=\prod_{c\ge c_0}
E_2\left(\frac{K_+(z)}{\sqrt c}\right)
E_2\left(\frac{K_-(z)}{\sqrt c}\right).
\label{eq:matched-phase-tail-product}
\end{align}
The same cutoff is used in both products and in all constants below.
The truncation in \eqref{eq:matched-phase-tail-product} is necessary:
the omitted factors of the full product \(\mathcal C\) are zero-free
sufficiently near the puncture, but they change its normalization.

For \(\sigma\in\{+,-\}\), write
\[
t_c=c^{-1/2},
\qquad
\alpha_{\sigma,c}=z_\sigma(t_c).
\]
Thus
\(\alpha_{+,c}=\alpha_c\) and
\(\alpha_{-,c}=\overline{\alpha_c}\).
We shall also use the holomorphic regular parts
\begin{equation}
\label{eq:regular-phase-parts}
\kappa_\sigma(z)=K_\sigma(z)-z^{-1},
\qquad
\omega_\sigma(z)=h_\sigma(z)-z^{-2}-bz^{-1},
\end{equation}
extended through zero.  By Section~\ref{sec:local-phase},
\begin{equation}
\label{eq:regular-phase-values}
\kappa_\sigma(0)=\frac b2,
\qquad
\omega_\sigma(0)=w_0.
\end{equation}

\begin{lemma}[Factorwise comparison]
\label{lem:product-factor-comparison}
For either phase, put \(a_\sigma(t)=z_\sigma(t)\).
On sufficiently small common disks in \(z\) and \(t\), the function
\begin{equation}
\label{eq:joint-conformal-comparison}
L_\sigma(z,t)
=\frac{z(v_\sigma(z)-t)}
       {v_\sigma(z)(z-a_\sigma(t))}
\end{equation}
extends to a jointly holomorphic, nonvanishing function, with
\[
L_\sigma(z,0)=1,
\qquad
L_\sigma(0,t)=\frac{t}{a_\sigma(t)}.
\]
The second quotient is interpreted as \(1\) at \(t=0\).

There is a jointly holomorphic logarithm \(\ell_\sigma(z,t)\),
normalized by \(\ell_\sigma(z,0)=0\), such that
\begin{equation}
\label{eq:regularized-comparison-summand}
r_\sigma(z,t)
=\ell_\sigma(z,t)
+t\kappa_\sigma(z)
+\frac{t^2}{2}\omega_\sigma(z)
\end{equation}
satisfies, on a fixed smaller closed \(z\)-disk,
\begin{equation}
\label{eq:uniform-comparison-remainder}
\sup_z|r_\sigma(z,t)|\le C|t|^3
\end{equation}
for all sufficiently small \(t\), uniformly in \(\sigma\).

Define
\begin{equation}
\label{eq:single-branch-counterterms}
d_{2,\sigma}(t)=\frac{t^2-a_\sigma(t)^2}{2},
\qquad
d_{1,\sigma}(t)=t+\frac b2t^2-a_\sigma(t).
\end{equation}
Both are \(O(t^3)\), and on the punctured \(z\)-disk,
\begin{equation}
\label{eq:single-factor-comparison}
\frac{E_2(tK_\sigma(z))}
     {E_2(a_\sigma(t)/z)}
=
\exp\left(
\frac{d_{2,\sigma}(t)}{z^2}
+\frac{d_{1,\sigma}(t)}{z}
+r_\sigma(z,t)
\right).
\end{equation}
At a common zero of numerator and denominator, the quotient denotes
its holomorphic, nonvanishing extension.
\end{lemma}

\begin{proof}
Fix one phase and temporarily write \(v=v_\sigma\) and
\(a=a_\sigma\).  Choose a disk on which \(v\) is conformal, and restrict
the \(t\)-disk so that \(a(t)\) lies in it.  The divided difference
\[
Q(z,a)=
\begin{cases}
\dfrac{v(z)-v(a)}{z-a},&z\ne a,\\[6pt]
v'(a),&z=a
\end{cases}
\]
is jointly holomorphic.  For example, on the disk it is represented by
\[
Q(z,a)=\int_0^1v'(a+u(z-a))\,du.
\]
It is nonzero off the diagonal by injectivity of \(v\), and on the
diagonal because \(v'\ne0\).  Since \(v(a(t))=t\),
\[
L_\sigma(z,t)=\frac{z}{v(z)}Q(z,a(t)).
\]
The factor \(z/v(z)\) extends holomorphically and without zeros through
zero.  This proves the asserted extension and nonvanishing of
\(L_\sigma\).  Evaluation gives
\[
L_\sigma(z,0)=1,
\qquad
L_\sigma(0,t)=\frac{t}{a_\sigma(t)}.
\]
For \(t\ne0\), its value at the other apparent singularity is
\[
L_\sigma(a_\sigma(t),t)
=\frac{a_\sigma(t)v_\sigma'(a_\sigma(t))}{t}\ne0.
\]

On a smaller fixed closed \(z\)-disk, \(L_\sigma(z,t)\to1\) uniformly
as \(t\to0\).  Shrinking the \(t\)-disk makes
\(|L_\sigma-1|<1/2\) there.  The logarithmic power series at \(1\)
therefore supplies a jointly holomorphic logarithm
\(\ell_\sigma\), with \(\ell_\sigma(z,0)=0\).

For each fixed \(z\ne0\), and sufficiently small \(t\),
\[
L_\sigma(z,t)
=\frac{1-tK_\sigma(z)}{1-a_\sigma(t)/z}.
\]
Using
\[
a_\sigma(t)=t+\frac b2t^2+O(t^3)
\]
and expanding the logarithms at \(t=0\), we obtain
\[
\begin{aligned}
\ell_\sigma(z,t)
&=-tK_\sigma(z)-\frac{t^2}{2}h_\sigma(z)
  +\frac{a_\sigma(t)}z
  +\frac{a_\sigma(t)^2}{2z^2}
  +O_z(t^3)\\
&=-t\kappa_\sigma(z)
  -\frac{t^2}{2}\omega_\sigma(z)+O_z(t^3).
\end{aligned}
\]
The Taylor coefficients in \(t\) are holomorphic functions of \(z\).
Their displayed identities therefore extend through \(z=0\).
Consequently
\[
r_\sigma(z,t)=t^3q_\sigma(z,t)
\]
for a jointly holomorphic function \(q_\sigma\).  Boundedness on
smaller closed disks proves \eqref{eq:uniform-comparison-remainder}.

The expansion of \(a_\sigma\) also gives
\[
t^2-a_\sigma(t)^2=O(t^3),
\qquad
t+\frac b2t^2-a_\sigma(t)=O(t^3).
\]
Finally, away from the zeros of the denominator,
\[
\begin{aligned}
\frac{E_2(tK_\sigma(z))}
     {E_2(a_\sigma(t)/z)}
={}&L_\sigma(z,t)\\
&{}\times
\exp\left(
tK_\sigma(z)+\frac{t^2h_\sigma(z)}2
-\frac{a_\sigma(t)}z
-\frac{a_\sigma(t)^2}{2z^2}
\right).
\end{aligned}
\]
Substitution of \eqref{eq:regular-phase-parts} gives
\eqref{eq:single-factor-comparison}.  Its right-hand side is
holomorphic and nonvanishing on the punctured disk, proving the
claimed removable extension of the quotient.  Equivalently, the
corresponding identity after multiplication by
\(E_2(a_\sigma(t)/z)\) holds at its zeros as well.
\end{proof}

\begin{theorem}[Comparison of phase-indexed and reciprocal canonical products]
\label{thm:product-comparison}
For \(c_0\) sufficiently large, there is a disk \(D_\varepsilon\)
on which the following conclusions hold.

The products \(P_0\) and \(\mathcal C_{c_0}\) converge absolutely and
normally on compact subsets of \(D_\varepsilon^*\), and have identical
zero divisors there: the canonical points
\(\alpha_c,\overline{\alpha_c}\), \(c\ge c_0\), that lie in this disk,
each with multiplicity one.

The constants
\begin{align}
A_2
&=\frac12\sum_{c\ge c_0}
\left(
\frac2c-\alpha_c^2-\overline{\alpha_c}^{\,2}
\right),
\label{eq:comparison-counterterm-A2}\\
A_1
&=\sum_{c\ge c_0}
\left(
\frac2{\sqrt c}+\frac bc
-\alpha_c-\overline{\alpha_c}
\right)
\label{eq:comparison-counterterm-A1}
\end{align}
are real and absolutely convergent.  There is a holomorphic function
\(H_0\) on \(D_\varepsilon\) such that
\begin{equation}
\label{eq:matched-product-comparison}
\frac{\mathcal C_{c_0}(z)}{P_0(z)}
=
\exp\left(
\frac{A_2}{z^2}+\frac{A_1}{z}+H_0(z)
\right),
\qquad z\in D_\varepsilon^*,
\end{equation}
where the quotient is extended through its removable singularities.

With the logarithms normalized as in
Lemma~\ref{lem:product-factor-comparison}, the regular term is the
normally convergent series
\begin{equation}
\label{eq:comparison-regular-series}
H_0(z)=
\sum_{c\ge c_0}\sum_{\sigma\in\{+,-\}}
\left(
\ell_\sigma(z,t_c)
+t_c\kappa_\sigma(z)
+\frac{t_c^2}{2}\omega_\sigma(z)
\right).
\end{equation}
Its value at the puncture is
\begin{equation}
\label{eq:comparison-regular-value}
H_0(0)=
\sum_{c\ge c_0}
\left(
-2\log\left(\frac{|\alpha_c|}{c^{-1/2}}\right)
+\frac b{\sqrt c}+\frac{w_0}{c}
\right),
\end{equation}
an absolutely convergent real series.
\end{theorem}

\begin{proof}
Choose the disk and parameter range of
Lemma~\ref{lem:product-factor-comparison}, inside the inverse
neighbourhood of Section~\ref{sec:local-phase}, and take \(c_0\) sufficiently large that
all \(t_c\), \(c\ge c_0\), belong to that range.

The estimate \(|\alpha_c|=O(c^{-1/2})\) gives
\(\sum_{c\ge c_0}|\alpha_c|^3<\infty\).
On a compact subset of \(\mathbb C\setminus\{0\}\), the arguments
\(\alpha_c/z\) and \(\overline{\alpha_c}/z\) are therefore uniformly
small for large \(c\), with summable cubic bounds.  The primary-factor
estimate from Lemma~\ref{lem:universal-kernel} proves absolute normal
convergence of \(P_0\).  Its sufficiently late product tails are
zero-free, so its zeros are exactly the indicated canonical points.
They are simple by Proposition~\ref{prop:local-branch-separation}.
Absolute normal convergence of \(\mathcal C_{c_0}\) follows from
Theorem~\ref{thm:branch-resolved-product}; its inverse-root selection
gives the same divisor.  Points outside the chosen disk are, of
course, not included in this local divisor statement.

For each branch, the inverse expansion in
Lemma~\ref{lem:local-inverse-phase} gives
\[
d_{2,\sigma}(t_c)=O(c^{-3/2}),
\qquad
d_{1,\sigma}(t_c)=O(c^{-3/2}).
\]
Summing \eqref{eq:single-branch-counterterms} over the two phases
gives exactly \eqref{eq:comparison-counterterm-A2} and
\eqref{eq:comparison-counterterm-A1}.  Their convergence is absolute.
Conjugacy of the two inverse germs shows that both constants are real.

By \eqref{eq:uniform-comparison-remainder}, the summands in
\eqref{eq:comparison-regular-series} are uniformly \(O(c^{-3/2})\)
on a fixed closed disk about zero.  Thus the series converges normally
there and defines a holomorphic function through zero.

To establish the product identity without dividing at zeros, truncate
both products at an integer \(C\ge c_0\).  Multiplication of the
identities in Lemma~\ref{lem:product-factor-comparison} gives
\[
\mathcal C_{c_0,C}(z)
=
P_{0,C}(z)
\exp\left(
\frac{A_{2,C}}{z^2}
+\frac{A_{1,C}}z
+H_{0,C}(z)
\right),
\]
where the subscript \(C\) denotes the corresponding finite sums or
products.  This identity holds throughout the punctured disk,
including at their common zeros.  Absolute normal convergence of
the products and normal convergence of the exponent on punctured-disk
compact subsets permit passage to the limit.  Hence
\[
\mathcal C_{c_0}(z)
=
P_0(z)\exp\left(
\frac{A_2}{z^2}+\frac{A_1}z+H_0(z)
\right)
\]
there.  The exponential is nonvanishing, which proves
\eqref{eq:matched-product-comparison} with the asserted extension.

At zero,
\[
\ell_\sigma(0,t)
=\log\left(\frac{t}{a_\sigma(t)}\right),
\]
with the logarithm continued from \(t=0\).  For positive real \(t\),
the two branches and their normalized logarithms are conjugate.
Together with \eqref{eq:regular-phase-values}, this gives
\[
\sum_{\sigma\in\{+,-\}}r_\sigma(0,t_c)
=
-2\log\left(\frac{|\alpha_c|}{t_c}\right)
+bt_c+w_0t_c^2.
\]
Evaluation of the normally convergent series proves
\eqref{eq:comparison-regular-value}.  Its cancellation can also be
seen directly from Lemma~\ref{lem:local-inverse-phase}:
\[
\log\left(\frac{a_\sigma(t)}t\right)
=\frac b2t+\frac{w_0}{2}t^2+O(t^3).
\]
Thus the paired summand in
\eqref{eq:comparison-regular-value} is \(O(t_c^3)\), proving its
absolute convergence explicitly.
\end{proof}

The number \(H_0(0)\) records the regular normalization remaining after
the two singular exponential terms have been removed.  Like
\(A_1\) and \(A_2\), it depends on the chosen cutoff \(c_0\).

For the moment interpretation, define
\begin{equation}
\label{eq:canonical-moment-function}
\Xi_0(s)=
\sum_{c\ge c_0}
\left(\alpha_c^s+\overline{\alpha_c}^{\,s}\right),
\qquad \Re s>2.
\end{equation}
The powers use the principal logarithm on the right half-plane:
\[
\alpha_{\sigma,c}^{\,s}
=\exp\bigl(s\operatorname{Log}\alpha_{\sigma,c}\bigr).
\]
In particular, the second term in
\eqref{eq:canonical-moment-function} is the power of the conjugate
point, not the conjugate of \(\alpha_c^s\). The continuation used below is the local moment-zeta
construction of \cite[Theorem 3.19]{HambletonGoodspeed},
written with a matched Hurwitz-zeta cutoff;
we include its short proof.

\begin{corollary}[Moment expressions for the counterterms]
\label{cor:moment-counterterms}
The series \eqref{eq:canonical-moment-function} converges absolutely
and locally uniformly on \(\Re s>2\).  It admits a meromorphic
continuation to \(\Re s>0\) of the form
\begin{equation}
\label{eq:moment-hurwitz-decomposition}
\Xi_0(s)
=
2\zeta(s/2,c_0)
+bs\,\zeta((s+1)/2,c_0)
+\mathcal H(s),
\end{equation}
where \(\mathcal H\) is holomorphic on \(\Re s>0\), and
\(\zeta(s,a)\) denotes the Hurwitz zeta function.

The counterterms are the regular values
\begin{align}
A_2
&=
\frac12
\left.
\left(
2\zeta(s/2,c_0)-\Xi_0(s)
\right)\right|_{s=2},
\label{eq:A2-moment-value}\\
A_1
&=
\left.
\left(
2\zeta(s/2,c_0)
+bs\,\zeta((s+1)/2,c_0)
-\Xi_0(s)
\right)\right|_{s=1}.
\label{eq:A1-moment-value}
\end{align}
Each displayed combination is holomorphic at its evaluation point.
\end{corollary}

\begin{proof}
Write
\[
z_\sigma(t)=t\beta_\sigma(t),
\qquad
\beta_\sigma(0)=1.
\]
Choose the holomorphic logarithm of \(\beta_\sigma\) normalized to
vanish at zero.  For positive \(t\) sufficiently small,
\[
\operatorname{Log}z_\sigma(t)
=\log t+\log\beta_\sigma(t).
\]
The inverse expansion gives
\[
\beta_\sigma(t)=1+\frac b2t+O(t^2).
\]
Consequently, uniformly for \(s\) in any compact subset
\(K\subset\mathbb C\),
\[
\exp\bigl(s\log\beta_\sigma(t)\bigr)
=1+\frac{bs}{2}t+O_K(t^2).
\]
Substitution of \(t=t_c\) and summation over the two phases yield
\begin{equation}
\label{eq:paired-moment-asymptotic}
\alpha_c^s+\overline{\alpha_c}^{\,s}
=
2c^{-s/2}
+bs\,c^{-(s+1)/2}
+e_c(s),
\qquad
|e_c(s)|\le C_Kc^{-(\Re s+2)/2}.
\end{equation}
Each \(e_c\) is entire in \(s\).

The original moment series is absolutely and locally uniformly
convergent for \(\Re s>2\).  The remainder series
\[
\mathcal H(s)=\sum_{c\ge c_0}e_c(s)
\]
converges normally for \(\Re s>0\).  Summing
\eqref{eq:paired-moment-asymptotic} first for \(\Re s>2\), and then
using the classical meromorphic continuation of the Hurwitz zeta
function, proves \eqref{eq:moment-hurwitz-decomposition}. Its only possible Hurwitz-zeta poles in this half-plane
occur at $s=2$ and $s=1$; see
\cite[Section 25.11(i)]{DLMF}.

For the first counterterm, the series
\[
\sum_{c\ge c_0}
\left(
2c^{-s/2}-\alpha_c^s-\overline{\alpha_c}^{\,s}
\right)
\]
converges normally on \(\Re s>1\), by
\eqref{eq:paired-moment-asymptotic}.  It equals
\(2\zeta(s/2,c_0)-\Xi_0(s)\) initially for \(\Re s>2\),
and hence gives its holomorphic extension near \(s=2\).
Evaluation there proves \eqref{eq:A2-moment-value}.

For the second counterterm,
\[
2\zeta(s/2,c_0)
+bs\,\zeta((s+1)/2,c_0)-\Xi_0(s)
=-\mathcal H(s)
\]
is holomorphic on \(\Re s>0\).  Evaluating its normally convergent
subtraction series at \(s=1\) gives
\eqref{eq:comparison-counterterm-A1}, proving
\eqref{eq:A1-moment-value}.
\end{proof}

The evaluations in
\eqref{eq:A2-moment-value}--\eqref{eq:A1-moment-value} are values of the
holomorphic combinations, rather than separate evaluations of
singular terms.  In particular, the factor \(bs\) must be retained
before taking the second limit.  Since
\[
b(s-1)\zeta((s+1)/2,c_0)\longrightarrow2b,
\]
replacing \(bs\) by \(b\) prematurely would change that regular value
from \(A_1\) to \(A_1-2b\).  No continuation of \(\Xi_0\) beyond
\(\Re s>0\) is needed for these formulas.

\begin{proposition}[Restoring the finite head]
\label{prop:finite-head-comparison}
After possibly restricting the disk in
Theorem~\ref{thm:product-comparison}, the quotient of the full
phase-indexed product by \(P_0\) is
\begin{equation}
\label{eq:full-product-comparison}
\frac{\mathcal C(z)}{P_0(z)}
=
z^{-2(c_0-1)}
\exp\left(
\frac{\widetilde A_2}{z^2}
+\frac{\widetilde A_1}{z}
+\widetilde H_0(z)
\right),
\end{equation}
where \(\widetilde H_0\) is holomorphic through zero and
\begin{align}
\widetilde A_2-A_2
&=\sum_{1\le c<c_0}\frac1c,
\label{eq:finite-head-A2}\\
\widetilde A_1-A_1
&=\sum_{1\le c<c_0}
\left(\frac2{\sqrt c}+\frac bc\right).
\label{eq:finite-head-A1}
\end{align}
The quotient is again interpreted by holomorphic extension at common
zeros.
\end{proposition}

\begin{proof}
For each of the finitely many integers \(1\le c<c_0\), put
\[
B_{\sigma,c}(z)
=zK_\sigma(z)-\sqrt c\,z
=1+z\bigl(\kappa_\sigma(z)-\sqrt c\bigr).
\]
These functions are holomorphic at zero and satisfy
\(B_{\sigma,c}(0)=1\).  There is therefore a common smaller disk on
which all are zero-free.  Choose their logarithms by
\(\log B_{\sigma,c}(0)=0\).

For \(t_c=c^{-1/2}\),
\[
1-t_cK_\sigma(z)
=-t_cz^{-1}B_{\sigma,c}(z).
\]
Pairing the two phases gives the exact identity
\[
(1-t_cK_+(z))(1-t_cK_-(z))
=c^{-1}z^{-2}B_{+,c}(z)B_{-,c}(z).
\]
In particular, no logarithm of the negative real number \(-t_c\)
is required.  Using \eqref{eq:regular-phase-parts}, we obtain
\[
\begin{aligned}
&E_2(t_cK_+(z))E_2(t_cK_-(z))\\
&\qquad =
z^{-2}
\exp\left(
\frac{1/c}{z^2}
+\frac{2/\sqrt c+b/c}{z}
+H_{\mathrm{head},c}(z)
\right),
\end{aligned}
\]
where
\[
H_{\mathrm{head},c}(z)
=
-\log c+
\sum_{\sigma\in\{+,-\}}
\left(
\log B_{\sigma,c}(z)
+\frac{\kappa_\sigma(z)}{\sqrt c}
+\frac{\omega_\sigma(z)}{2c}
\right)
\]
is holomorphic through zero.  Here \(\log c\) is the real logarithm.

Absolute normal convergence of the products in Section~\ref{sec:branch-product} gives
\[
\mathcal C(z)
=
\mathcal C_{c_0}(z)
\prod_{1\le c<c_0}
E_2(t_cK_+(z))E_2(t_cK_-(z)).
\]
Multiplying the finite-head identities and applying
\eqref{eq:matched-product-comparison} proves
\eqref{eq:full-product-comparison}, with the shifts
\eqref{eq:finite-head-A2}--\eqref{eq:finite-head-A1} and
\[
\widetilde H_0(z)
=
H_0(z)+\sum_{1\le c<c_0}H_{\mathrm{head},c}(z).
\]
This formula includes all nonzero constant factors.  In particular,
\[
\widetilde H_0(0)-H_0(0)
=
\sum_{1\le c<c_0}
\left(
-\log c+\frac b{\sqrt c}+\frac{w_0}{c}
\right).
\]
Each paired head factor contributes exactly one factor \(z^{-2}\),
which accounts for the power \(z^{-2(c_0-1)}\).
\end{proof}

Thus matching the quasi-index cutoffs leaves precisely two singular
exponential counterterms and a holomorphic remainder.  Restoring the
finite head additionally introduces the explicit integral power of
\(z\) in \eqref{eq:full-product-comparison}.  These identities quantify
the normalization difference between the reciprocal and phase-indexed
products.  Section~\ref{sec:exact-divisor-growth} uses this comparison in the analysis of their
growth at the puncture.

\section{The growth obstruction for the exact canonical divisor}
\label{sec:exact-divisor-growth}

We now consider the local prescribed-divisor problem on a full punctured
disk.  The question is whether a zero-free modification of the canonical
product can reduce its growth at the puncture.  Throughout this section,
zero divisors retain their holomorphic multiplicities.

For a nonzero holomorphic function \(U\) on \(D_\varepsilon^*\), write
\[
M_U(r)=\max_{|z|=r}|U(z)|,
\qquad 0<r<\varepsilon,
\]
and define its quadratic type at zero by
\begin{equation}
\label{eq:quadratic-type-at-zero}
\tau(U)=\limsup_{r\downarrow0}r^2\log M_U(r).
\end{equation}
Thus finite quadratic type means \(\tau(U)<\infty\).
All results below concern the local canonical conjugate tail; no global
continuation or information about the right-hand zero divisor is used.

\begin{lemma}[Sharp growth of the canonical products]
\label{lem:canonical-product-growth}
For the fixed sufficiently large cutoff \(c_0\) of Section~\ref{sec:product-comparison},
\begin{equation}
\label{eq:canonical-products-sharp-growth}
\begin{aligned}
\log M_{P_0}(r)
&=2r^{-2}\log(1/r)+O(r^{-2}),\\
\log M_{\mathcal C}(r)
&=2r^{-2}\log(1/r)+O(r^{-2})
\end{aligned}
\qquad(r\downarrow0).
\end{equation}
\end{lemma}

\begin{proof}
Pass to the reciprocal variable and put
\[
P(w)=\prod_{c\ge c_0}
E_2(\alpha_cw)E_2(\overline{\alpha_c}w).
\]
The cubic primary-factor estimate and
\(\sum_{c\ge c_0}|\alpha_c|^3<\infty\) show that this product converges
normally on \(\mathbb C\).  Hence \(P\) is entire,
\(P(0)=1\), and \(P(w)=P_0(1/w)\) for \(w\ne0\).

By Proposition~\ref{prop:canonical-left-tail}, there is a fixed
\(A\ge1\) such that, for \(c\ge c_0\),
\begin{equation}
\label{eq:tail-estimates-for-growth}
|\alpha_c|\le Ac^{-1/2},
\qquad
\Re\alpha_c>0,
\qquad
\alpha_c^2+\overline{\alpha_c}^{\,2}
=\frac2c+O(c^{-3/2}).
\end{equation}
For large \(R\), set
\[
L=\lceil4A^2R^2\rceil.
\]
If \(|w|=R\) and \(c>L\), both factor arguments have modulus at most
\(1/2\).  Their logarithms normalized at zero therefore satisfy
\[
\begin{aligned}
&\left|
\sum_{c>L}
\left(
\log E_2(\alpha_cw)
+\log E_2(\overline{\alpha_c}w)
\right)
\right|\\
&\hspace{35mm}
\le CR^3\sum_{c>L}c^{-3/2}
=O(R^2),
\end{aligned}
\]
uniformly in the argument of \(w\).  In particular, the logarithmic
modulus of the product tail is \(O(R^2)\) in absolute value.

For the finite head, the logarithmic and linear terms admit the bounds
\[
\begin{aligned}
\sum_{c_0\le c\le L}
\left(
\log|1-\alpha_cw|
+\log|1-\overline{\alpha_c}w|
\right)
&\le
2\sum_{c_0\le c\le L}
\log(1+ARc^{-1/2})\\
&\le
2AR\sum_{c_0\le c\le L}c^{-1/2}
=O(R^2),
\end{aligned}
\]
and
\[
\left|
\Re\left(
w\sum_{c_0\le c\le L}
(\alpha_c+\overline{\alpha_c})
\right)
\right|
\le
2AR\sum_{c_0\le c\le L}c^{-1/2}
=O(R^2).
\]
The first upper bound remains valid at a zero, with
\(\log0=-\infty\).

The paired quadratic sum is real and satisfies
\[
S_L:=
\sum_{c_0\le c\le L}
(\alpha_c^2+\overline{\alpha_c}^{\,2})
=2\log L+O(1)
=4\log R+O(1).
\]
Its contribution to the logarithmic modulus is consequently
\[
\frac{S_L}{2}\Re(w^2)
\le 2R^2\log R+O(R^2).
\]
Combining the head and tail estimates proves
\begin{equation}
\label{eq:reciprocal-product-growth-upper}
\log M_P(R)\le2R^2\log R+O(R^2).
\end{equation}

For the matching lower bound, take \(w=-R\).  Since
\(\Re\alpha_c>0\),
\[
\log|1+R\alpha_c|
+\log|1+R\overline{\alpha_c}|
=\log|1+R\alpha_c|^2\ge0.
\]
The sum of these terms over the head is also \(O(R^2)\), by the
preceding upper estimate.  The linear head contribution is
\[
-R\sum_{c_0\le c\le L}
(\alpha_c+\overline{\alpha_c})=O(R^2),
\]
whereas the quadratic contribution is
\[
\frac{R^2}{2}S_L=2R^2\log R+O(R^2).
\]
The tail still contributes \(O(R^2)\) in absolute value.  Thus
\begin{equation}
\label{eq:negative-ray-product-growth}
\log|P(-R)|=2R^2\log R+O(R^2).
\end{equation}
There are no zeros of \(P\) on this ray.  Equations
\eqref{eq:reciprocal-product-growth-upper} and
\eqref{eq:negative-ray-product-growth} give
\[
\log M_P(R)=2R^2\log R+O(R^2).
\]
Taking \(R=1/r\) proves the assertion for \(P_0\).

Finally, Proposition~\ref{prop:finite-head-comparison} gives
\[
\mathcal C(z)=P_0(z)Q(z),
\]
where
\[
Q(z)=z^{-2(c_0-1)}
\exp\left(
\frac{\widetilde A_2}{z^2}
+\frac{\widetilde A_1}{z}
+\widetilde H_0(z)
\right)
\]
is holomorphic and zero-free on a sufficiently small punctured disk.
Uniformly on \(|z|=r\),
\[
\begin{aligned}
|\log|Q(z)||\,
&\le
2(c_0-1)|\log r|
+|\widetilde A_2|r^{-2}
+|\widetilde A_1|r^{-1}
+O(1)\\
&=O(r^{-2}).
\end{aligned}
\]
Consequently,
\[
e^{-Cr^{-2}}|P_0(z)|
\le|\mathcal C(z)|
\le e^{Cr^{-2}}|P_0(z)|
\qquad(|z|=r).
\]
These inequalities include the common zeros.  Taking maxima proves
\[
\log M_{\mathcal C}(r)
=\log M_{P_0}(r)+O(r^{-2}),
\]
and completes the proof.
\end{proof}

\begin{theorem}[Sharp exact-divisor growth classification]
\label{thm:exact-divisor-growth}
Let \(U\not\equiv0\) be holomorphic on a full punctured disk about zero.
Suppose that, after possibly shrinking the disk, its zero divisor is
exactly that of \(P_0\): the canonical conjugate-tail divisor, with
multiplicity one at each canonical point and no additional zeros.
Then the extended limit exists and satisfies
\begin{equation}
\label{eq:exact-divisor-growth-dichotomy}
\lim_{r\downarrow0}
\frac{\log M_U(r)}{r^{-2}\log(1/r)}
\in\{2,+\infty\}.
\end{equation}
The finite alternative occurs precisely when, on a sufficiently small
punctured disk,
\begin{equation}
\label{eq:minimal-growth-gauge-classification}
U(z)=P_0(z)z^k
\exp\left(\frac a{z^2}+\frac d z+g(z)\right),
\end{equation}
where \(k\in\mathbb Z\), \(a,d\in\mathbb C\), and \(g\) is holomorphic
at zero.  In this case,
\begin{equation}
\label{eq:exact-divisor-minimal-growth}
\log M_U(r)
=2r^{-2}\log(1/r)+O(r^{-2}).
\end{equation}
No finite-order or finite-type hypothesis on \(U\) is required.
\end{theorem}

\begin{proof}
Put
\[
F(w)=U(1/w),
\qquad
P(w)=P_0(1/w),
\]
using the entire extension of \(P\) constructed in
Lemma~\ref{lem:canonical-product-growth}.
Choose \(R_0\) sufficiently large that \(F\) and \(P\) have identical
zero divisors on
\[
\Omega=\{w:|w|>R_0\}.
\]
Their quotient
\[
Q(w)=\frac{F(w)}{P(w)}
\]
extends holomorphically and without zeros across their common zeros
in \(\Omega\).

We first account for the topology of this exterior domain.  For
\(R>R_0\), the integer
\[
\ell=\frac{1}{2\pi i}
\int_{|w|=R}\frac{Q'(w)}{Q(w)}\,dw
\]
is the winding number of the nonvanishing image curve, with the circle
oriented counterclockwise.  Cauchy's theorem on annuli shows that it
is independent of \(R\).
The holomorphic differential
\[
\frac{Q'(w)}{Q(w)}-\frac{\ell}{w}
\]
has zero integral around a generator of the exterior domain, and
therefore around every closed curve there.  It has a holomorphic
primitive \(B\).  Adjusting the additive constant gives
\begin{equation}
\label{eq:exterior-zero-free-factor}
Q(w)=w^\ell e^{B(w)}.
\end{equation}
Thus removing the winding number, rather than assuming the existence
of a logarithm of \(Q\), produces the required single-valued
holomorphic logarithm.

Write its Laurent expansion as
\begin{equation}
\label{eq:exterior-logarithm-laurent}
B(w)=\sum_{j\in\mathbb Z}\beta_jw^j.
\end{equation}
This series converges normally on compact subannuli of \(\Omega\);
no restriction has been imposed on its positive Laurent part.

For \(H=F\) or \(P\), define the circular mean
\[
\mu_H(R)=\frac{1}{2\pi}
\int_0^{2\pi}\log|H(Re^{i\theta})|\,d\theta.
\]
Zeros on a circle cause only integrable logarithmic singularities.
The circular-mean identities used below hold at such radii as well.
Indeed, one may factor the finitely many zeros in a neighbourhood of
the circle and use
\[
\frac{1}{2\pi}\int_0^{2\pi}
\log|Re^{i\theta}-a|\,d\theta
=\log\max(R,|a|).
\]
The logarithmic singularity when \(R=|a|\) is integrable, and this
formula gives the continuous boundary-radius extension.

Since $P$ is entire and $P(0)=1$, Jensen's formula
\cite[Chapter XI]{Conway} gives
\begin{equation}
\label{eq:canonical-product-circular-mean}
\mu_P(R)
=\sum_{|a|\le R}m_P(a)\log\frac{R}{|a|}
\ge0.
\end{equation}
For completeness, this mean is \(O(R^2)\).  If \(n_P(t)\) counts the
zeros of \(P\) in \(|w|\le t\), with multiplicity, then
\(|\alpha_c|\le Ac^{-1/2}\) implies
\[
n_P(t)\le2A^2t^2.
\]
Integration of the counting function therefore gives
\[
\mu_P(R)=\int_0^R\frac{n_P(t)}{t}\,dt=O(R^2).
\]
Taking circular means in
\eqref{eq:exterior-zero-free-factor} and
\eqref{eq:exterior-logarithm-laurent} yields
\begin{equation}
\label{eq:exterior-circular-mean}
\mu_F(R)
=\mu_P(R)+\ell\log R+\Re\beta_0
\ge-C\log R
\end{equation}
for all sufficiently large \(R\).

For \(j\ge1\), define
\[
A_j(H,R)=\frac{1}{2\pi}
\int_0^{2\pi}
\log|H(Re^{i\theta})|e^{-ij\theta}\,d\theta.
\]
The integrable function
\[
\log M_H(R)-\log|H(Re^{i\theta})|
\]
is nonnegative almost everywhere, and its \(j\)-th Fourier coefficient
is \(-A_j(H,R)\).  Hence
\begin{equation}
\label{eq:log-modulus-fourier-bound}
|A_j(H,R)|\le\log M_H(R)-\mu_H(R).
\end{equation}
In particular, by \eqref{eq:canonical-product-circular-mean} and
Lemma~\ref{lem:canonical-product-growth},
\begin{equation}
\label{eq:canonical-product-fourier-bound}
|A_j(P,R)|
\le\log M_P(R)
=O(R^2\log R).
\end{equation}

The Laurent series converges uniformly on each fixed circle.
Since \(\Re B=(B+\overline B)/2\), its Fourier coefficients give the
exact identity
\begin{equation}
\label{eq:exterior-fourier-identity}
A_j(F,R)-A_j(P,R)
=
\frac12\left(
\beta_jR^j+\overline{\beta_{-j}}R^{-j}
\right),
\qquad j\ge1.
\end{equation}
The term \(\ell\log R\) contributes only to the circular mean.

Suppose first that \(\beta_j\ne0\) for some fixed \(j\ge3\).
Combining
\eqref{eq:exterior-circular-mean}--\eqref{eq:exterior-fourier-identity}
gives, for every sufficiently large \(R\),
\[
\begin{aligned}
\log M_F(R)
&\ge \mu_F(R)+|A_j(F,R)|\\
&\ge
\frac{|\beta_j|}{2}R^j
-\frac{|\beta_{-j}|}{2}R^{-j}
-CR^2\log R-C\log R.
\end{aligned}
\]
It follows that
\[
\frac{\log M_F(R)}{R^2\log R}\longrightarrow+\infty.
\]
This argument selects a single nonzero coefficient and remains valid
when infinitely many positive Laurent coefficients are present.
It gives an all-radius lower bound, not merely a subsequence estimate.

Suppose instead that \(\beta_j=0\) for every \(j\ge3\).
The remaining Laurent series has the form
\[
B(w)=\beta_2w^2+\beta_1w+g(1/w),
\]
where
\[
g(z)=\beta_0+\sum_{m=1}^{\infty}\beta_{-m}z^m
\]
is holomorphic on a disk about zero.  In particular,
\(g(1/w)=\beta_0+O(R^{-1})\) uniformly on \(|w|=R\).
Equation \eqref{eq:exterior-zero-free-factor} then implies
\[
e^{-CR^2}|P(w)|
\le |F(w)|
\le e^{CR^2}|P(w)|
\qquad(|w|=R)
\]
for all sufficiently large \(R\), including at common zeros.
Taking maxima and using
Lemma~\ref{lem:canonical-product-growth} proves
\[
\log M_F(R)
=2R^2\log R+O(R^2).
\]
Returning to \(z=1/w\), and setting
\[
k=-\ell,\qquad a=\beta_2,\qquad d=\beta_1,
\]
gives \eqref{eq:minimal-growth-gauge-classification} and
\eqref{eq:exact-divisor-minimal-growth}.

Conversely, every function of the form
\eqref{eq:minimal-growth-gauge-classification} has the prescribed
divisor on a sufficiently small punctured disk.  Its zero-free factor
has logarithmic modulus bounded in absolute value by \(Cr^{-2}\)
on \(|z|=r\), since \(g\) is bounded near zero.  Taking maxima once
again proves \eqref{eq:exact-divisor-minimal-growth}.
This establishes both the dichotomy and its stated classification.
\end{proof}

\begin{corollary}[Finite quadratic type requires additional zeros]
\label{cor:no-finite-type-exact-divisor}
Every nonzero holomorphic function having exactly the canonical
conjugate-tail divisor on a sufficiently small full punctured disk
satisfies
\begin{equation}
\label{eq:exact-divisor-infinite-type}
\tau(U)=+\infty.
\end{equation}
Consequently, if a nonzero function of finite quadratic type contains
the canonical tail in its zero divisor, its complementary zero divisor
must be nonempty arbitrarily close to zero.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:exact-divisor-growth},
\[
r^2\log M_U(r)
=
\frac{\log M_U(r)}{r^{-2}\log(1/r)}
\,\log(1/r).
\]
The first factor tends either to \(2\) or to \(+\infty\), while the
second tends to \(+\infty\).  Thus
\(r^2\log M_U(r)\to+\infty\), proving
\eqref{eq:exact-divisor-infinite-type}.

If the complementary divisor of a finite-quadratic-type function
vanished on some punctured neighbourhood, that function would have
exactly the canonical divisor there, contradicting the first
assertion.  Additional divisor multiplicity must therefore occur
arbitrarily close to the puncture.
\end{proof}

The obstruction concerns the exact divisor, independently of its
zero-free normalization.  The canonical tail alone forces the
\(r^{-2}\log(1/r)\) scale; a finite-quadratic-type function containing
that tail requires additional zeros near zero.  For comparison, the
local estimate \(W(z)=O(z^{-2})\) and the elementary bound
\(|\sin u|\le e^{|u|}\) give
\(\log M_G(r)=O(r^{-2})\), consistently with the additional branches
identified in Proposition~\ref{prop:local-branch-separation}.
Section~\ref{sec:divisor-completion} examines the quantitative restrictions on the complementary
divisor through the canonical tail's divergent paired second moment.

\section{Necessary divisor completion and second-moment cancellation}
\label{sec:divisor-completion}

Corollary~\ref{cor:no-finite-type-exact-divisor} shows that finite
quadratic type requires a complementary zero divisor.  We now determine
the logarithmic second-moment cancellation that this divisor must supply.

Let \(U\not\equiv0\) be holomorphic on \(D_{\varepsilon_0}^*\), and
suppose its zero divisor contains every sufficiently late canonical
conjugate pair.  Choose \(0<\varepsilon<\varepsilon_0\) so that \(U\)
has no zeros on \(|z|=\varepsilon\), and the canonical points in
\(D_\varepsilon^*\) form a suffix indexed by \(c\ge c_0\).
Such a choice is possible by the eventual strict decrease of
\(|\alpha_c|\) established in the proof of
Proposition~\ref{prop:local-branch-separation}, together with discreteness
of the zeros of \(U\).  Fixed finite changes of the canonical cutoff or
outer radius affect the moment estimates below only by bounded terms.

Write \(m_U(t)\) for the multiplicity of a zero of \(U\).  The
additional divisor is obtained by subtracting one copy of each
\(\alpha_c,\overline{\alpha_c}\), \(c\ge c_0\).  Denote its multiplicity
by \(m(t)\).  Thus excess multiplicity at a canonical point belongs
to the additional divisor.  For \(R>\varepsilon^{-1}\), define
\begin{equation}
\label{eq:additional-zero-count}
N_{\mathrm{add}}(R)
=
\sum_{\substack{t\ \mathrm{additional}\\
                1/R\le |t|<\varepsilon}}m(t).
\end{equation}
Every such sum is finite: its annulus has compact closure inside the
original holomorphy domain.  We retain the displayed inclusive inner
cutoff throughout, without assuming that the corresponding circles
are zero-free.

All statements concern a full punctured disk.  No analogue on a
punctured right half-disk is asserted.

\begin{lemma}[The canonical paired second moment]
\label{lem:canonical-second-moment}
For the sufficiently late canonical suffix,
\begin{equation}
\label{eq:canonical-second-moment}
\sum_{\substack{c\ge c_0\\|\alpha_c|\ge1/R}}
\left(\alpha_c^2+\overline{\alpha_c}^{\,2}\right)
=4\log R+O(1)
\qquad(R\to\infty).
\end{equation}
The sum is real, and its summands are positive for all sufficiently
large \(c\).  The estimate holds for every sufficiently large \(R\),
including radii at which equality occurs in the cutoff.
\end{lemma}

\begin{proof}
Proposition~\ref{prop:canonical-left-tail} gives
\[
\alpha_c^2+\overline{\alpha_c}^{\,2}
=\frac2c+O(c^{-3/2}).
\]
It also gives
\[
|\alpha_c|
=c^{-1/2}+\frac b{2c}+O(c^{-3/2}),
\qquad
|\alpha_c|^{-1}
=\sqrt c-\frac b2+O(c^{-1/2}).
\]
Since \(|\alpha_c|\) is eventually strictly decreasing, the indices
included in the sum are
\[
c_0\le c\le C(R),
\qquad
C(R)=R^2+O(R).
\]
Indeed, the reciprocal-modulus estimate bounds the cutoff between
quasi-indices of the form \\
\((R-D)^2\) and \((R+D)^2\), for a fixed
\(D\).  Including an index at equality preserves these bounds.

The error terms in the paired moments are absolutely summable.
Consequently,
\[
\begin{aligned}
\sum_{\substack{c\ge c_0\\|\alpha_c|\ge1/R}}
\left(\alpha_c^2+\overline{\alpha_c}^{\,2}\right)
&=
2\sum_{c_0\le c\le C(R)}\frac1c+O(1)\\
&=2\log C(R)+O(1)\\
&=4\log R+O(1).
\end{aligned}
\]
Each paired moment is real, and its asymptotic \(2/c\) proves eventual
positivity.  The divergence is therefore a property of the zero
locations themselves, independent of product normalization.
\end{proof}

Under inversion, a zero \(t\) becomes the exterior zero \(a=1/t\),
with the same multiplicity.  In particular, the prescribed pair becomes
\[
a_c=\frac1{\alpha_c},
\qquad
\overline{a_c}=\frac1{\overline{\alpha_c}}.
\]
If \(F(w)=U(1/w)\), finite quadratic type supplies an upper bound
\[
\log M_F(R)\le CR^2
\]
for all sufficiently large \(R\); conversely, such an upper bound
implies \(\tau(U)<\infty\).
The following exterior version of the quadratic Lindel\"of condition
proves the ordinary radial moment bound needed here.  Its proof does
not require an entire extension of \(F\).

\begin{proposition}[Quadratic Lindel\"of condition on an exterior domain]
\label{prop:quadratic-lindelof}
Let \(F\not\equiv0\) be holomorphic on \(|w|>R_0\), and suppose
\[
\log M_F(R)\le CR^2
\]
for all sufficiently large \(R\).
Fix \(\rho>R_0\) such that \(F\) has no zeros on \(|w|=\rho\), and set
\[
N_F(R)=
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}m_F(a).
\]
Then, for every sufficiently large \(R\),
\begin{equation}
\label{eq:exterior-quadratic-lindelof}
N_F(R)=O(R^2),
\qquad
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
\frac{m_F(a)}{a^2}=O(1).
\end{equation}
The second estimate is a bounded ordinary radial partial sum.
Both conclusions include zeros on \(|w|=R\).
\end{proposition}

\begin{proof}
Choose a zero-free annular collar of \(|w|=\rho\), and let
\[
\nu=\frac1{2\pi i}
\int_{|w|=\rho}\frac{F'(w)}{F(w)}\,dw.
\]
This is an integer.  Removing this winding number gives, on the collar,
\[
F(w)=w^\nu e^{B_*(w)},
\qquad
B_*(w)=\sum_{j\in\mathbb Z}\beta_jw^j.
\]
Indeed, the logarithmic derivative of \(F(w)w^{-\nu}\) has zero
period around the annulus and hence has a holomorphic primitive.
The Laurent series is normally convergent on smaller subannuli.

For each \(R>\rho\), form the finite product
\[
p_R(w)=
\prod_{\substack{F(a)=0\\\rho<|a|\le R}}
(1-w/a)^{m_F(a)}.
\]
After removing these zeros, \(F/p_R\) is holomorphic and zero-free on
an annulus containing the inner collar and the circle \(|w|=R\).
To see this also when boundary zeros occur, remove them with their
full multiplicities and choose the outer edge of the annulus before
the next zero modulus.  Discreteness of the zeros permits this choice.

Every factor of \(p_R\) has winding number zero on the inner circle.
Thus
\begin{equation}
\label{eq:finite-annular-factorization}
F(w)=w^\nu e^{B_R(w)}p_R(w)
\end{equation}
on this annulus, for a holomorphic \(B_R\).  Its logarithm may be
chosen so that on a sufficiently small inner collar
\[
B_R(w)
=
B_*(w)
-
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
m_F(a)\log(1-w/a),
\]
where the factor logarithms are normalized at zero.

Write
\[
S_R=
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
\frac{m_F(a)}{a^2}.
\]
Expansion of the finite logarithmic sum shows that the constant,
quadratic and inverse-quadratic Laurent coefficients of \(B_R\) are,
respectively,
\begin{equation}
\label{eq:annular-logarithm-coefficients}
\beta_0,
\qquad
\beta_2+\frac12S_R,
\qquad
\beta_{-2}.
\end{equation}

We record explicitly the boundary interpretation of the circular
integrals.  For \(|a|\le R\), the mean and second Fourier coefficient
of \(\log|1-Re^{i\theta}/a|\) are
\begin{equation}
\label{eq:linear-factor-circle-integrals}
\log\frac R{|a|},
\qquad
-\frac{\overline a^{\,2}}{4R^2}.
\end{equation}
For \(|a|<R\), these follow by writing
\[
\log|1-Re^{i\theta}/a|
=
\log(R/|a|)
+\log|1-aR^{-1}e^{-i\theta}|
\]
and using the logarithmic series.
The formulas persist at \(|a|=R\) by convergence in \(L^1\).
For justification, when \(1/2\le s\le1\),
\[
|1-se^{i\theta}|^2
=(1-s)^2+4s\sin^2(\theta/2),
\]
so the absolute logarithms are bounded by an integrable function of
the form
\[
C+\bigl|\log|\sin(\theta/2)|\bigr|.
\]
Dominated convergence therefore applies to the mean and Fourier
integrals.  In particular, all subsequent formulas hold at boundary
zero radii.

Let
\[
\mu_F(R)=\frac1{2\pi}
\int_0^{2\pi}\log|F(Re^{i\theta})|\,d\theta.
\]
Taking means in \eqref{eq:finite-annular-factorization}, and using
\eqref{eq:annular-logarithm-coefficients} and
\eqref{eq:linear-factor-circle-integrals}, gives the annular Jensen
identity
\begin{equation}
\label{eq:annular-jensen-finite-type}
\mu_F(R)
=
\mu_F(\rho)+\nu\log(R/\rho)
+
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
m_F(a)\log\frac R{|a|}.
\end{equation}
Consequently,
\[
\mu_F(R)\ge-C_1\log R.
\]
Moreover,
\[
N_F(R)\log2
\le
\mu_F(2R)-\mu_F(\rho)-\nu\log(2R/\rho).
\]
Since \(\mu_F(2R)\le\log M_F(2R)\), the assumed upper bound proves
\(N_F(R)=O(R^2)\).

Now use the second Fourier coefficient
\[
A_2(F,R)=\frac1{2\pi}
\int_0^{2\pi}
\log|F(Re^{i\theta})|e^{-2i\theta}\,d\theta.
\]
As in \eqref{eq:log-modulus-fourier-bound},
\[
|A_2(F,R)|
\le\log M_F(R)-\mu_F(R)
=O(R^2).
\]
Taking the same coefficient in
\eqref{eq:finite-annular-factorization} gives
\[
\begin{aligned}
A_2(F,R)
={}&
-\frac1{4R^2}
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
m_F(a)\overline a^{\,2}\\
&+\frac12\left(
\left(\beta_2+\frac12S_R\right)R^2
+\overline{\beta_{-2}}R^{-2}
\right).
\end{aligned}
\]
Hence
\begin{equation}
\label{eq:ordinary-radial-moment-formula}
S_R
=
\frac{4A_2(F,R)}{R^2}
-2\beta_2
-\frac{2\overline{\beta_{-2}}}{R^4}
+\frac1{R^4}
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
m_F(a)\overline a^{\,2}.
\end{equation}
The last sum has modulus at most \(R^2N_F(R)=O(R^4)\).
Every term on the right is therefore bounded, proving the second
assertion of \eqref{eq:exterior-quadratic-lindelof}.

The mean lower bound also gives
\[
-C_1\log R\le\log M_F(R)\le CR^2.
\]
Thus the two-sided notation \(\log M_F(R)=O(R^2)\) is justified under
the stated upper-bound hypothesis.
\end{proof}

The finite-type bound in this proposition is essential: an
order-at-most-two hypothesis alone would not supply the bounded
ordinary moment sum.

\begin{theorem}[Necessary second-moment cancellation for finite-type completions]
\label{thm:moment-cancellation}
Let \(U\not\equiv0\) be holomorphic on a full punctured neighbourhood
of zero, have finite quadratic type, and contain the canonical
conjugate tail in its zero divisor.  Choose the outer radius and
additional multiplicities as above.  Then
\begin{equation}
\label{eq:additional-moment-cancellation}
\sum_{\substack{t\ \mathrm{additional}\\
                1/R\le|t|<\varepsilon}}
m(t)t^2
=-4\log R+O(1)
\qquad(R\to\infty).
\end{equation}
Here \(O(1)\) is a bounded complex remainder.  In particular,
\begin{equation}
\label{eq:additional-real-imaginary-moments}
\begin{aligned}
\Re\sum_{\substack{t\ \mathrm{additional}\\
                   1/R\le|t|<\varepsilon}}m(t)t^2
&=-4\log R+O(1),\\
\Im\sum_{\substack{t\ \mathrm{additional}\\
                   1/R\le|t|<\varepsilon}}m(t)t^2
&=O(1).
\end{aligned}
\end{equation}
No Schwarz symmetry of \(U\) is assumed.
\end{theorem}

\begin{proof}
Set
\[
F(w)=U(1/w),
\qquad
\rho=\varepsilon^{-1}.
\]
The circle \(|w|=\rho\) is zero-free, and lies inside the exterior
holomorphy domain inherited from \(D_{\varepsilon_0}^*\).
Finite quadratic type gives
\(\log M_F(R)\le CR^2\) for large \(R\).
Proposition~\ref{prop:quadratic-lindelof} therefore implies
\[
\sum_{\substack{U(t)=0\\1/R\le|t|<\varepsilon}}
m_U(t)t^2
=
\sum_{\substack{F(a)=0\\\rho<|a|\le R}}
\frac{m_F(a)}{a^2}
=O(1).
\]
Inversion preserves each zero multiplicity and transforms the
displayed cutoff exactly.

By definition of the additional divisor, the finite sum on the left
is
\[
\begin{aligned}
&\sum_{\substack{c\ge c_0\\|\alpha_c|\ge1/R}}
\left(\alpha_c^2+\overline{\alpha_c}^{\,2}\right) + \sum_{\substack{t\ \mathrm{additional}\\
                1/R\le|t|<\varepsilon}}m(t)t^2.
\end{aligned}
\]
Lemma~\ref{lem:canonical-second-moment} now proves
\eqref{eq:additional-moment-cancellation}.
Taking real and imaginary parts gives
\eqref{eq:additional-real-imaginary-moments}.
\end{proof}

These are necessary moment conditions.  They are not asserted to be
sufficient for finite quadratic type.

\begin{corollary}[Additional zeros in the vertical sectors]
\label{cor:additional-angular-sector}
Under the hypotheses of Theorem~\ref{thm:moment-cancellation}, the
additional divisor has infinitely many distinct zero points in
\[
\mathcal V=\{t:|\Im t|>|\Re t|\},
\]
accumulating at zero.  More precisely,
\begin{equation}
\label{eq:additional-sector-weight}
\sum_{\substack{t\ \mathrm{additional}\\
                1/R\le|t|<\varepsilon\\
                |\Im t|>|\Re t|}}
m(t)\left((\Im t)^2-(\Re t)^2\right)
\ge4\log R-O(1).
\end{equation}
The accumulation conclusion concerns the union of the two vertical
sectors.
\end{corollary}

\begin{proof}
Write \(t=x+iy\).  Since
\[
\Re(t^2)=x^2-y^2,
\]
the additional points outside \(\mathcal V\) make nonnegative
contributions to the real second moment.  Thus
\eqref{eq:additional-real-imaginary-moments} implies
\[
\begin{aligned}
&\sum_{\substack{t\ \mathrm{additional}\\
                1/R\le|t|<\varepsilon\\t\in\mathcal V}}
m(t)(y^2-x^2)\\
&\qquad =
-\Re\sum_{\substack{t\ \mathrm{additional}\\
                    1/R\le|t|<\varepsilon}}m(t)t^2
+
\sum_{\substack{t\ \mathrm{additional}\\
                1/R\le|t|<\varepsilon\\t\notin\mathcal V}}
m(t)(x^2-y^2)\\
&\qquad \ge4\log R-O(1).
\end{aligned}
\]
This proves \eqref{eq:additional-sector-weight}.
A finite set of zero points, each of finite multiplicity, cannot
supply an unbounded sum of these fixed weights.  There must therefore
be infinitely many distinct additional points in \(\mathcal V\).
Every closed annulus inside the chosen neighbourhood contains only
finitely many zeros, including near the outer circle.  These points
must consequently accumulate at zero.
\end{proof}

\begin{theorem}[Lower bound for the additional zero density]
\label{thm:additional-density}
Under the hypotheses of Theorem~\ref{thm:moment-cancellation},
\begin{equation}
\label{eq:additional-density-limsup}
N_{\mathrm{add}}(R)=O(R^2),
\qquad
\limsup_{R\to\infty}
\frac{N_{\mathrm{add}}(R)}{R^2}\ge2.
\end{equation}
In particular, the additional divisor has quadratic counting size
along an unbounded sequence of radii.
\end{theorem}

\begin{proof}
The upper bound follows immediately from
Proposition~\ref{prop:quadratic-lindelof}, since the additional divisor
is a sub-divisor of the full zero divisor.

For the lower bound, work in reciprocal coordinates and set
\[
n_{\mathrm{add}}(R)
=
\sum_{\substack{a\ \mathrm{reciprocal\ additional}\\
                \rho<|a|\le R}}m(1/a)
=N_{\mathrm{add}}(R),
\qquad \rho=\varepsilon^{-1}.
\]
Here \(n_{\mathrm{add}}(\rho)=0\).
For every reciprocal zero included at radius \(R\),
\[
\frac1{|a|^2}
=
\frac1{R^2}
+2\int_{|a|}^R\frac{du}{u^3}.
\]
Summing this identity with multiplicities gives the exact
partial-summation formula
\begin{equation}
\label{eq:additional-radial-partial-summation}
\sum_{\substack{a\ \mathrm{reciprocal\ additional}\\
                \rho<|a|\le R}}
\frac{m(1/a)}{|a|^2}
=
\frac{n_{\mathrm{add}}(R)}{R^2}
+
2\int_\rho^R\frac{n_{\mathrm{add}}(u)}{u^3}\,du.
\end{equation}
This formula includes atoms at the upper endpoint.

The complex cancellation theorem and the triangle inequality imply
\begin{equation}
\label{eq:additional-absolute-moment-lower}
4\log R-O(1)
\le
\left|
\sum_{\substack{a\ \mathrm{reciprocal\ additional}\\
                \rho<|a|\le R}}
\frac{m(1/a)}{a^2}
\right|
\le
\sum_{\substack{a\ \mathrm{reciprocal\ additional}\\
                \rho<|a|\le R}}
\frac{m(1/a)}{|a|^2}.
\end{equation}
Suppose, to the contrary, that the limsup in
\eqref{eq:additional-density-limsup} were less than \(2\).
Choose a fixed \(q<2\) such that
\[
n_{\mathrm{add}}(u)\le qu^2
\]
for every sufficiently large \(u\).  Formula
\eqref{eq:additional-radial-partial-summation} would then give
\[
\sum_{\substack{a\ \mathrm{reciprocal\ additional}\\
                \rho<|a|\le R}}
\frac{m(1/a)}{|a|^2}
\le2q\log R+O(1),
\]
contradicting \eqref{eq:additional-absolute-moment-lower}.
This proves the required coefficient \(2\).

The limsup bound supplies arbitrarily large radii with
\(N_{\mathrm{add}}(R)\ge R^2\), while the upper bound holds at all
large radii.  Hence quadratic counting size occurs along an
unbounded sequence.  No full counting asymptotic is implied.
\end{proof}

All these conclusions use the inclusive cutoff in
\eqref{eq:additional-zero-count}.  The exterior proof applies at every
radius, including boundary zero radii.  In particular, no exclusion
of such radii is needed.  Changing their inclusion changes a second
moment by at most \(O(1)\), since the boundary multiplicity is
\(O(R^2)\) and each inverse-square weight has modulus \(R^{-2}\).
Boundary counts themselves need not differ by \(O(1)\).

We finally apply the result to the Goodspeed factorization
\[
G=\mathcal C\mathcal E
\]
of Theorem~\ref{thm:branch-resolved-product}.
The local estimate \(W(z)=O(z^{-2})\) and the sine representation give \\
\(\log M_G(r)=O(r^{-2})\), so \(G\) has finite quadratic type.
On a sufficiently small common neighbourhood, \(\mathcal C\) carries
exactly one copy of the canonical conjugate tail, and its divisor is
disjoint from that of \(\mathcal E\).  Consequently,
\begin{equation}
\label{eq:goodspeed-complement-moment}
\sum_{\substack{\mathcal E(t)=0\\
                1/R\le|t|<\varepsilon}}
m_{\mathcal E}(t)t^2
=-4\log R+O(1).
\end{equation}
Thus the complementary branches supply precisely the required
logarithmic compensation.

The leading cancellation is also visible directly in the inverse
germs.  For \(t=c^{-1/2}\), Lemma~\ref{lem:local-inverse-phase} gives
\[
z_+(-t)^2+z_-(-t)^2=2t^2+O(t^3),
\]
whereas
\[
\sum_{\sigma\in\{+,-\}}
\left(z_\sigma(it)^2+z_\sigma(-it)^2\right)
=-4t^2+O(t^4).
\]
The six complementary branches therefore contribute
\[
-\frac2c+O(c^{-3/2})
\]
at a fixed quasi-index.  Their individual radial cutoffs are
\(c\le R^2+O(R)\); replacing these by \(c\le R^2\) changes the moments
only by bounded terms.  Summation recovers
\eqref{eq:goodspeed-complement-moment}, in agreement with the general
theorem.

The present results establish necessary cancellation, sector
accumulation and a lower density coefficient.  Attainment of the
density bound and the analysis of explicit finite-type completions
are deferred to Section~\ref{sec:extremal-completions}.

\section{Extremal completions and failure of uniqueness}
\label{sec:extremal-completions}

We now allow additional zeros and ask for the smallest quadratic type
of a completion of the canonical upper tail or of both canonical
conjugate tails.  This differs from the exact-divisor problem of
Section~\ref{sec:exact-divisor-growth}, where additional zeros were
excluded.  We also distinguish minimum quadratic type from minimum
additional zero density.

All functions at the puncture are considered on a sufficiently small
full punctured disk.  Prescribed zeros have multiplicity at least one;
no symmetry assumption is imposed unless explicitly stated.

\begin{theorem}[Sharp quadratic-type lower bounds]
\label{thm:sharp-tail-type}
Let \(U\not\equiv0\) be holomorphic on a full punctured neighbourhood
of zero.  If \(U(\alpha_c)=0\) for every sufficiently large \(c\), then
\[
\tau(U)\ge\pi.
\]
If both \(U(\alpha_c)=0\) and
\(U(\overline{\alpha_c})=0\) for every sufficiently large \(c\), then
\[
\tau(U)\ge2\pi.
\]
The one-tail bound is attained by
\[
U_+(z)=\sin(\pi h_+(z)),
\qquad
\tau(U_+)=\pi.
\]
\end{theorem}

\begin{proof}
The inequalities are immediate when \(\tau(U)=+\infty\), so assume
that the quadratic type is finite.  On a neighbourhood of the closed
exterior right half-plane, define
\[
\Phi(w)=z_+(w^{-1/2}),
\]
using the square-root branch positive on the positive real axis.
For sufficiently large \(|w|\), Lemma~\ref{lem:local-inverse-phase}
gives
\[
\Phi'(w)
=-\frac12z_+'(w^{-1/2})w^{-3/2}\ne0,
\qquad
|\Phi(w)|^{-2}=|w|+O(|w|^{1/2}),
\]
uniformly for \(\Re w\ge0\).
Consequently, for every positive \(a>\tau(U)\), the function
\[
f(w)=U(\Phi(w))
\]
satisfies
\begin{equation}
\label{eq:phase-chart-exponential-bound}
\log|f(w)|\le a|w|+C
\end{equation}
there.  Indeed, first use a quadratic-type bound with coefficient
strictly between \(\tau(U)\) and \(a\), and then absorb the
\(O(|w|^{1/2})\) error into the remaining margin.

The prescribed upper tail gives \(f(c)=0\).
If the lower tail is also prescribed, put
\[
w_c=h_+(\overline{\alpha_c})
=c+2iA_0(\overline{\alpha_c}).
\]
The local expansions yield
\begin{equation}
\label{eq:lower-tail-in-upper-chart}
w_c
=c+O(c^{-2})
+i\left(2c^{-1/2}+O(c^{-1})\right).
\end{equation}
Moreover,
\[
v_+(\overline{\alpha_c})=w_c^{-1/2}.
\]
The sign is positive because both sides are asymptotic to
\(c^{-1/2}\).  Inverse uniqueness therefore gives
\(\Phi(w_c)=\overline{\alpha_c}\), so \(f(w_c)=0\).
These points are distinct from the positive integers for sufficiently
large \(c\).  The nonvanishing derivative of \(\Phi\) preserves
multiplicities.

We give the half-plane counting argument, including its normalization.
Choose a positive real \(d\) so that the line \(\Re w=d\) contains
no zeros of \(f\) in its exterior domain, and set
\[
g(\zeta)=f(\zeta+d),
\qquad
u(\zeta)=\log|g(\zeta)|.
\]
Such a choice is possible because the zero set is countable.
The function \(g\) is holomorphic across the exterior imaginary axis,
has no zeros there, and satisfies
\[
u(\zeta)\le a|\zeta|+C.
\]
Choose a fixed sufficiently large inner radius \(r_0\) whose right
semicircle is zero-free.  Let \(R\to\infty\) through radii whose outer
right semicircles are also zero-free.

On the right half-annulus
\[
r_0<|\zeta|<R,\qquad \Re\zeta>0,
\]
use the harmonic kernel
\[
K_R(\zeta)
=\Re\left(\frac1\zeta-\frac{\zeta}{R^2}\right).
\]
Green's identity, with small circles excised around the zeros, gives
\begin{equation}
\label{eq:half-annular-carleman}
\begin{aligned}
&\sum_{\substack{g(\zeta)=0\\
r_0<|\zeta|<R,\ \Re\zeta>0}}
m_g(\zeta)K_R(\zeta)\\
&\quad=
\frac1{\pi R}
\int_{-\pi/2}^{\pi/2}
u(Re^{i\theta})\cos\theta\,d\theta\\
&\qquad\quad+
\frac1{2\pi}\int_{r_0}^R
\bigl(u(iy)+u(-iy)\bigr)
\left(\frac1{y^2}-\frac1{R^2}\right)dy
+O(1).
\end{aligned}
\end{equation}
For clarity, on the outer semicircle \(K_R=0\) and
\(\partial_nK_R=-2\cos\theta/R^2\); on the vertical boundary
\(K_R=0\) and
\(\partial_nK_R=-(y^{-2}-R^{-2})\).
The fixed inner-boundary integral is \(O(1)\), since it is zero-free.
These boundary derivatives, together with
\(\Delta\log|g|=2\pi\sum m_g(\zeta)\delta_\zeta\), give exactly
the coefficients in \eqref{eq:half-annular-carleman}.

Since $u(Re^{i\theta})\le aR+C$ and
$\cos\theta\ge 0$ for $-\pi/2\le\theta\le\pi/2$,
the outer integral is bounded above by
\[
\frac{1}{\pi R}
\int_{-\pi/2}^{\pi/2}
u(Re^{i\theta})\cos\theta\,d\theta
\le \frac{2a}{\pi}+O(R^{-1})=O(1).
\]
The vertical integral is at most
\[
\frac a\pi
\int_{r_0}^R\left(\frac1y-\frac y{R^2}\right)dy+O(1)
=\frac a\pi\log R+O(1).
\]
Every zero on the left-hand side has nonnegative weight, because
\[
K_R(re^{i\theta})
=\left(\frac1r-\frac r{R^2}\right)\cos\theta\ge0
\]
in the half-annulus.

Each prescribed shifted sequence
\[
\zeta_c=c-d,
\qquad\text{or}\qquad
\zeta_c=w_c-d
\]
contributes \(\log R+O(1)\).
Indeed, for either sequence,
\[
|\zeta_c|=c+O(1),
\qquad
\Re(1/\zeta_c)=c^{-1}+O(c^{-2}),
\]
whereas
\[
R^{-2}\sum_{|\zeta_c|<R}\Re\zeta_c=O(1).
\]
Thus one prescribed tail forces \(1\le a/\pi\), and both force
\(2\le a/\pi\).  Letting \(a\downarrow\tau(U)\) proves the bounds.
Additional zeros cannot weaken them because their kernel weights are
nonnegative.  No entire extension of \(f\) has been used.

For sharpness of the one-tail bound, \(U_+\) is holomorphic locally
and vanishes at \(\alpha_c\) because \(h_+(\alpha_c)=c\).
Uniformly on \(|z|=r\),
\[
h_+(z)=z^{-2}+O(r^{-1}),
\]
so the elementary sine bound gives
\[
\log M_{U_+}(r)\le\pi r^{-2}+O(r^{-1})+O(1).
\]
On the ray \(z_r=re^{i\pi/4}\),
\[
|\Im h_+(z_r)|=r^{-2}+O(r^{-1}).
\]
Since
\[
|\sin(\pi u)|\ge\sinh(\pi|\Im u|),
\]
we obtain
\[
\log|U_+(z_r)|
\ge\pi r^{-2}-O(r^{-1})-O(1).
\]
Therefore \(\tau(U_+)=\pi\).  Its divisor includes further zeros;
it is not the exact canonical upper divisor.
\end{proof}

\begin{proposition}[Extremality of the Goodspeed function]
\label{prop:goodspeed-extremal-type}
The Goodspeed function satisfies
\[
\tau(G)=2\pi.
\]
It therefore attains the two-tail lower bound in
Theorem~\ref{thm:sharp-tail-type}.
\end{proposition}

\begin{proof}
The Laurent expansion of \(W\) and the sine bound give
\[
\log M_G(r)\le2\pi r^{-2}+O(r^{-1})+O(1).
\]
Again take \(z_r=re^{i\pi/4}\).  Then
\[
|\Im W(z_r)|=r^{-2}+O(r^{-1}),
\qquad
|\sin(\pi W(z_r))|^2
\ge \sinh^2(\pi|\Im W(z_r)|).
\]
On the other hand, \(|\sin(\pi z_r)|^2=O(r^2)\).
The reverse triangle inequality consequently shows that, for small
\(r\),
\[
\begin{aligned}
|G(z_r)|
&\ge\pi^{-2}
\left(
|\sin(\pi W(z_r))|^2-|\sin(\pi z_r)|^2
\right),\\
\log|G(z_r)|
&\ge2\pi r^{-2}-O(r^{-1})-O(1).
\end{aligned}
\]
The exponential term cannot be cancelled by the \(O(r^2)\) term.
The upper and lower bounds prove the asserted type.
\end{proof}

We next return to the reciprocal canonical product.  Put
\[
P(w)=P_0(1/w),
\]
with its entire extension at \(w=0\), and define
\[
V_{\mathrm{rot}}(w)=P(w)P(-iw).
\]
For an entire function \(V\) of finite quadratic type, write
\[
h_V(\theta)
=\limsup_{R\to\infty}
\frac{\log|V(Re^{i\theta})|}{R^2}.
\]
These indicators use the reciprocal angle: an original-plane angle
\(\vartheta\) corresponds to \(\theta=-\vartheta\).

\begin{lemma}[Indicator of the rotated canonical product]
\label{lem:rotated-product-indicator}
The function \(V_{\mathrm{rot}}\) is entire and has finite quadratic
type.  Its indicator is the continuous \(2\pi\)-periodic function
\begin{equation}
\label{eq:rotated-product-indicator}
H(\theta)=
\begin{cases}
3\pi\sin(2\theta),&0<\theta<\pi/2,\\
-\pi\sin(2\theta),&\pi/2<\theta<2\pi,
\end{cases}
\end{equation}
with \(H(0)=H(\pi/2)=0\).
Away from these two rays, the defining limsup is a limit, uniformly
on closed angular subintervals.  Moreover,
\begin{equation}
\label{eq:rotated-uniform-angular-upper}
\limsup_{R\to\infty}\,
\sup_{\theta\in[0,2\pi]}
\left(
\frac{\log|V_{\mathrm{rot}}(Re^{i\theta})|}{R^2}
-H(\theta)
\right)\le0.
\end{equation}
\end{lemma}

\begin{proof}
The elementary identity
\[
q(u):=E_2(u)E_2(-iu)
=(1-u)(1+iu)e^{(1-i)u}
\]
cancels the quadratic exponential exactly.  Absolute normal
convergence permits the regrouping
\begin{equation}
\label{eq:rotated-block-product}
V_{\mathrm{rot}}(w)
=
\prod_{c\ge c_0}q(\alpha_cw)q(\overline{\alpha_c}w).
\end{equation}
Thus no quadratic counterterm is suppressed in this grouping.

We first establish a global, though not sharp, finite-type bound.
For \(|w|=R\), split the product at \(c=LR^2\), with \(L\) a fixed
sufficiently large constant.  In the head,
\[
\log|q(u)|\le2\log(1+|u|)+\sqrt2|u|,
\]
and \(|\alpha_c|\le Ac^{-1/2}\).  Its logarithmic modulus is therefore
bounded above by
\[
C\sum_{c\le LR^2}
\left(\log(1+ARc^{-1/2})+Rc^{-1/2}\right)
=O(R^2).
\]
For the tail, the logarithm normalized at zero satisfies
\(\log q(u)=O(|u|^3)\) when \(|u|\le1/2\).  Hence the tail contributes
\[
O\left(R^3\sum_{c>LR^2}c^{-3/2}\right)=O(R^2).
\]
This proves \(\log M_{V_{\mathrm{rot}}}(R)=O(R^2)\).

We now compute the sharp sectorial asymptotic.
Fix a closed angular set avoiding the positive real and positive
imaginary rays.  Split the quasi-indices into
\[
c<\epsilon R^2,\qquad
\epsilon R^2\le c\le LR^2,\qquad
c>LR^2.
\]
For sufficiently small fixed \(\epsilon\), the arguments in the first
range have modulus at least \(2\).  The estimate
\[
|\log|q(u)||\le C(1+\log|u|+|u|)
\qquad(|u|\ge2)
\]
shows that its contribution, divided by \(R^2\), has absolute value
at most
\[
C\left(\sqrt\epsilon+
\epsilon(1+|\log\epsilon|)\right)+o(1).
\]
Here one may use
\(\sum_{c\le m}c^{-1/2}=O(\sqrt m)\) and
\(\log(m!)\ge m\log m-m\).
The large-index tail contributes at most \(CL^{-1/2}\) after the same
normalization.

In the middle range, writing \(x=c/R^2\), the inverse-germ expansion
gives
\[
R\alpha_c=x^{-1/2}+O_{\epsilon,L}(R^{-1}),
\qquad
R\overline{\alpha_c}=x^{-1/2}+O_{\epsilon,L}(R^{-1}).
\]
The model arguments stay away from the two zeros of \(q\).
Uniform continuity on the resulting compact sets therefore gives
uniform Riemann-sum convergence.  Letting first \(R\to\infty\),
then \(\epsilon\downarrow0\) and \(L\to\infty\), we obtain
\begin{equation}
\label{eq:rotated-integral-limit}
\frac{\log|V_{\mathrm{rot}}(Re^{i\theta})|}{R^2}
\longrightarrow
2\Re\mathcal I(e^{i\theta}),
\end{equation}
uniformly on the chosen angular set, where
\[
\mathcal I(z)
=
2\int_0^\infty s
\left(
\operatorname{Log}(1-z/s)
+\operatorname{Log}(1+iz/s)
+(1-i)z/s
\right)ds.
\]
The logarithms are principal.  The integral is holomorphic off the
positive real and positive imaginary rays.  Near infinity its
integrand is \(O(s^{-2})\), because the linear and quadratic terms
cancel; near zero it is bounded by
\(C(1+s|\log s|)\) on compact subsets of either sector.

Differentiation under the integral gives
\[
\begin{aligned}
\mathcal I''(z)
&=
2\int_0^\infty
s\left(-\frac1{(s-z)^2}+\frac1{(s+iz)^2}\right)ds\\
&=2\left(\operatorname{Log}(-z)-\operatorname{Log}(iz)\right).
\end{aligned}
\]
The last evaluation follows from
\(\int s(s+a)^{-2}ds=\operatorname{Log}(s+a)+a/(s+a)\).
The integral also satisfies
\(\mathcal I(\lambda z)=\lambda^2\mathcal I(z)\) for \(\lambda>0\).
Thus its linear and constant integration terms vanish, and
\[
\mathcal I(z)=
\begin{cases}
-\dfrac{3\pi i}{2}z^2,&0<\arg z<\pi/2,\\[2mm]
+\dfrac{\pi i}{2}z^2,&\pi/2<\arg z<2\pi.
\end{cases}
\]
Equation \eqref{eq:rotated-integral-limit} proves
\eqref{eq:rotated-product-indicator} away from the two exceptional
rays.  This argument uses the actual canonical zeros; the middle-range
estimate explicitly controls their perturbation from \(c^{-1/2}\).

We complete the angular control by a sector maximum principle.
Suppose an entire function \(V\) satisfies
\(\log M_V(R)=O(R^2)\), and on two rays
\(\theta_1<\theta_2\), with \(\theta_2-\theta_1<\pi/2\), one has
\[
\log|V(Re^{i\theta_j})|\le A_jR^2+C.
\]
Choose \(b_*\in\mathbb C\) so that
\(\Re(b_*e^{2i\theta_j})=A_j\).
Then
\begin{equation}
\label{eq:quadratic-sector-majorant}
\log|V(Re^{i\theta})|
\le
R^2
\frac{
A_1\sin2(\theta_2-\theta)
+A_2\sin2(\theta-\theta_1)
}{
\sin2(\theta_2-\theta_1)
}
+C'
\end{equation}
throughout the exterior sector.

For completeness, apply the maximum principle to
\(V(w)e^{-b_*w^2}\) after multiplying by
\[
\exp\left(-\eta(e^{-i\theta_m}w)^p\right),
\qquad
\theta_m=\frac{\theta_1+\theta_2}{2},
\qquad
2<p<\frac{\pi}{\theta_2-\theta_1}.
\]
Use the holomorphic power on the sector.  Its real exponent is
uniformly negative on the outer arc, where it dominates the
\(O(R^2)\) growth.  The boundary rays and a fixed inner arc are
bounded uniformly for \(0<\eta\le1\).
Let the outer radius tend to infinity and then \(\eta\downarrow0\).
This proves \eqref{eq:quadratic-sector-majorant}.

Apply this principle in a wedge of width \(2\delta<\pi/2\) around
either exceptional ray.  On its boundary, the sectorial asymptotic
already proved gives upper coefficients \(O(\delta)\).
Taking equal upper coefficients \(C\delta+\eta\) in
\eqref{eq:quadratic-sector-majorant} bounds the whole wedge by
\[
\frac{C\delta+\eta}{\cos(2\delta)}R^2+O(1).
\]
Since \(H(\theta)=O(\delta)\) in these wedges, this estimate and the
uniform sectorial limits prove
\eqref{eq:rotated-uniform-angular-upper}.

In particular, the exceptional-ray indicators are at most zero.
They cannot be negative.  If one were negative, choose a fixed
negative upper coefficient on that ray and an \(O(\delta)+\eta\)
upper coefficient on a neighbouring ray at angle \(\delta\).
Formula \eqref{eq:quadratic-sector-majorant}, evaluated at the
midpoint, would give a negative upper coefficient bounded away from
zero as \(\delta,\eta\downarrow0\).  This contradicts the known
interior indicator, which tends to zero there.
The same argument covers a hypothetical indicator of \(-\infty\)
by choosing any finite negative upper coefficient.
The boundary indicators are therefore zero.
\end{proof}

\begin{theorem}[Simultaneously extremal rotated completion]
\label{thm:extremal-rotated-completion}
Define
\[
U_{\mathrm{rot}}(z)=P_0(z)P_0(iz),
\qquad
U_{\min}(z)=e^{i\pi/z^2}U_{\mathrm{rot}}(z).
\]
These functions are holomorphic on the punctured plane and have,
sufficiently near zero, the four distinct simple branches
\[
\alpha_c,\quad\overline{\alpha_c},
\quad-i\alpha_c,\quad-i\overline{\alpha_c}.
\]
Their quadratic types are
\[
\tau(U_{\mathrm{rot}})=3\pi,
\qquad
\tau(U_{\min})=2\pi.
\]
Relative to the prescribed canonical conjugate tail, both have
\begin{equation}
\label{eq:rotated-additional-density}
N_{\mathrm{add}}(R)=2R^2+O(R),
\qquad
\lim_{R\to\infty}\frac{N_{\mathrm{add}}(R)}{R^2}=2.
\end{equation}
Thus \(U_{\min}\) attains both the minimum two-tail quadratic type
and the lower additional-density coefficient of
Theorem~\ref{thm:additional-density}.
\end{theorem}

\begin{proof}
Holomorphy follows from that of \(P_0\) on \(\mathbb C\setminus\{0\}\).
The zeros of \(P_0(iz)\) are exactly
\(-i\alpha_c,-i\overline{\alpha_c}\).
For sufficiently late indices, the four branches are distinct:
their arguments lie near the positive real and negative imaginary
axes, while the two members within each pair are distinct.
Zeros from different quasi-indices cannot coincide, because their
moduli are eventually strictly decreasing with \(c\).
All these zeros are simple.  Local divisor statements retain only
the listed points lying in the chosen punctured disk.

In reciprocal coordinates,
\[
U_{\mathrm{rot}}(1/w)=V_{\mathrm{rot}}(w).
\]
Lemma~\ref{lem:rotated-product-indicator} supplies a uniform angular
upper bound with maximum \(3\pi\), and the ray \(\theta=\pi/4\)
has limiting coefficient \(3\pi\).  Thus
\(\tau(U_{\mathrm{rot}})=3\pi\); the maximum-modulus conclusion
uses the uniform upper bound, not merely a fixed-ray indicator.

For the normalized completion,
\[
U_{\min}(1/w)=e^{i\pi w^2}V_{\mathrm{rot}}(w).
\]
Its indicator is
\[
H_{\min}(\theta)=H(\theta)-\pi\sin(2\theta).
\]
Explicitly, it equals \(2\pi\sin(2\theta)\) in the first quadrant
and \(-2\pi\sin(2\theta)\) outside that quadrant, with zero boundary
values.  Its maximum is \(2\pi\).
The uniform upper bound in
\eqref{eq:rotated-uniform-angular-upper} persists after adding this
continuous quadratic term, and the ray \(\theta=\pi/4\) supplies
the matching lower bound.  Hence \(\tau(U_{\min})=2\pi\).

The additional branches have exactly the canonical moduli.
The radial-cutoff calculation in
Lemma~\ref{lem:canonical-second-moment} therefore gives
\[
N_{\mathrm{add}}(R)
=
2\#\{c\ge c_0:|\alpha_c|\ge1/R\}+O(1)
=2R^2+O(R).
\]
The fixed outer cutoff changes only the finite term.

Finally,
\[
(-i\alpha_c)^2+(-i\overline{\alpha_c})^2
=-\alpha_c^2-\overline{\alpha_c}^{\,2}.
\]
Thus the canonical and additional paired second moments cancel
exactly at each quasi-index.  Finite type was established separately
through the product estimates, rather than inferred from this
cancellation alone.
\end{proof}

Ordinary zero-free gauge freedom already gives many functions with
the same divisor and type as \(G\): if \(g\) is holomorphic at zero,
then \(Ge^g\) has both properties.  Real Taylor coefficients of \(g\)
preserve Schwarz symmetry and positivity on a sufficiently small
positive real interval.  The next construction demonstrates a
different phenomenon: the complementary divisor itself need not
be the Goodspeed divisor.

\begin{proposition}[Fourfold completion and failure of uniqueness]
\label{prop:fourfold-nonuniqueness}
The function
\[
U_4(z)=P_0(z)P_0(iz)P_0(-z)P_0(-iz)
\]
is holomorphic on \(\mathbb C\setminus\{0\}\) and satisfies
\[
\tau(U_4)=2\pi.
\]
For its reciprocal entire function \(V_4(w)=U_4(1/w)\),
\[
h_{V_4}(\theta)=2\pi|\sin(2\theta)|
\]
at every angle.

Its sufficiently late local zero branches are
\[
i^j\alpha_c,\quad i^j\overline{\alpha_c},
\qquad j=0,1,2,3,
\]
all distinct and simple.  Moreover,
\[
U_4(\overline z)=\overline{U_4(z)},
\qquad
U_4(x)>0
\]
for every sufficiently small nonzero real \(x\).
Its local zero divisor differs from that of \(G\).
Consequently, minimum two-tail quadratic type, Schwarz symmetry and
positivity on a positive real interval do not uniquely characterize
the Goodspeed function, even modulo zero-free factors.
\end{proposition}

\begin{proof}
Absolute normal convergence permits regrouping the four rotations.
The identity
\[
\prod_{\omega\in\{1,i,-1,-i\}}E_2(\omega u)=1-u^4
\]
gives the exact product
\[
V_4(w)=
\prod_{c\ge c_0}
(1-\alpha_c^4w^4)(1-\overline{\alpha_c}^{\,4}w^4).
\]
It also follows directly that
\[
V_4(w)=V_{\mathrm{rot}}(w)V_{\mathrm{rot}}(-w).
\]
Thus \(V_4\) is entire and has finite quadratic type.

Away from the four coordinate rays,
Lemma~\ref{lem:rotated-product-indicator} gives uniform sectorial
limits with coefficient
\[
H(\theta)+H(\theta+\pi)=2\pi|\sin(2\theta)|.
\]
Its uniform angular upper bound also gives
\[
\limsup_{R\to\infty}\sup_\theta
\left(
\frac{\log|V_4(Re^{i\theta})|}{R^2}
-2\pi|\sin(2\theta)|
\right)\le0.
\]
Hence the maximum-modulus type is at most \(2\pi\).
The ray \(\theta=\pi/4\) gives the matching limiting coefficient,
so the type is exactly \(2\pi\).
At a coordinate ray the indicator is at most zero; the one-sided
sector argument used in
Lemma~\ref{lem:rotated-product-indicator} excludes a negative value,
because the neighbouring sectorial values tend to zero.
This proves the indicator formula at every angle.

The divisor follows from the four rotated copies of \(P_0\).
For late \(c\), \(0<\arg\alpha_c<\pi/8\).
The eight rotated points at that index are therefore distinct.
A coincidence at different indices would force equal moduli,
contrary to eventual strict radial monotonicity.
Simplicity follows from simplicity of the canonical points and
nonvanishing derivatives of the rotations.

Conjugate pairing gives
\[
P_0(\overline z)=\overline{P_0(z)}.
\]
Conjugation permutes the four rotated factors, proving Schwarz
symmetry of \(U_4\).
For real \(x\ne0\),
\[
P_0(x)=
\prod_{c\ge c_0}|E_2(\alpha_c/x)|^2>0.
\]
The strict inequality follows from normal convergence and the
absence of real zeros.  The canonical points are also not purely
imaginary, so \(P_0(ix)\ne0\).  Consequently,
\[
U_4(x)=P_0(x)P_0(-x)|P_0(ix)|^2>0.
\]

To distinguish its divisor from that of \(G\), consider
\[
t_c=i\overline{\alpha_c}.
\]
This is a zero of \(U_4\), with
\[
\Re t_c=\Im\alpha_c>0,
\qquad
\arg t_c\longrightarrow\pi/2.
\]
By Proposition~\ref{prop:local-branch-separation}, every sufficiently
small right-half-disk zero of \(G\) is a canonical point, whose
argument tends to zero.  Hence \(G(t_c)\ne0\) for sufficiently large
\(c\).  The two local divisors are genuinely different.
The defining formula for \(G\) gives its Schwarz symmetry and its
strict positivity for sufficiently small positive real \(x\), so
both functions satisfy the stated symmetry and positivity conditions.
\end{proof}

Minimum type and minimum additional density are distinct extremal
properties.  The function \(U_{\min}\) attains both, with two
additional branches per late quasi-index.  The fourfold completion
has six additional branches and therefore
\[
N_{\mathrm{add}}^{U_4}(R)=6R^2+O(R).
\]
The six complementary Goodspeed branches in
Proposition~\ref{prop:local-branch-separation} likewise have moduli
\(c^{-1/2}+O(c^{-1})\), giving
\[
N_{\mathrm{add}}^G(R)=6R^2+O(R).
\]
Thus \(G\) attains minimum quadratic type while using more additional
zeros than the density-minimizing rotated completion.

No classification of all extremizers is asserted.  The examples prove
sharpness of the type and density bounds and failure of uniqueness
under the stated conditions.  Section~8 returns to the explicit Gamma
factors and their growth cancellation.

\section{Gamma-factor cancellation and limitations of global factorization}
\label{sec:gamma-cancellation}

The local factorizations distinguish two growth scales.  The individual
canonical products have logarithmically enhanced quadratic growth,
whereas their complete Goodspeed product has finite quadratic type.
We first quantify this contrast, and then examine the continuation of
the particular Gamma factors beyond their initial local domain.

Throughout the growth arguments, all phase functions and square roots
retain the normalizations of Section~\ref{sec:local-phase}.  In
particular,
\[
K_\pm(z)=z^{-1}+\frac b2+O(z),
\qquad
h_\pm(z)=z^{-2}+bz^{-1}+O(1).
\]

\begin{lemma}[Growth of the complementary branch-resolved product]
\label{lem:complementary-branch-growth}
The product \(\mathcal D\) satisfies
\begin{equation}
\label{eq:complementary-branch-growth}
\log M_{\mathcal D}(r)
=2r^{-2}\log(1/r)+O(r^{-2})
\qquad(r\downarrow0).
\end{equation}
Thus \(\mathcal C\) and \(\mathcal D\) have the same leading
maximum-modulus growth, although they select different inverse
branches of the positive phase targets.
\end{lemma}

\begin{proof}
We establish the kernel estimates needed for a uniform comparison.
For every fixed \(B>0\),
\begin{align}
\log M_J(R)
&=R^2\log R+O(R^2),
\label{eq:sharp-kernel-maximum}\\
\log|J(w)|
&=R^2\log R+O_B(R^2)
\quad\text{if }|w+R|\le B.
\label{eq:kernel-negative-shift}
\end{align}

For the upper bound in \eqref{eq:sharp-kernel-maximum}, split the
product at \(L=\lceil4R^2\rceil\).  On \(|w|\le R\), the logarithmic
and linear parts of the head are bounded above by
\[
2R\sum_{c\le L}c^{-1/2}=O(R^2),
\]
while its quadratic part is at most
\[
\frac{R^2}{2}\sum_{c\le L}\frac1c
=R^2\log R+O(R^2).
\]
The normalized logarithmic tail has absolute value at most
\[
CR^3\sum_{c>L}c^{-3/2}=O(R^2).
\]

For \eqref{eq:kernel-negative-shift}, instead take
\(L=\lceil4(R+B)^2\rceil\).
For large \(R\), \(\Re w<0\), so
\[
0\le\log|1-w/\sqrt c|
\le |w|/\sqrt c.
\]
The summed logarithmic and linear head terms are therefore
\(O_B(R^2)\) in absolute value.  Its quadratic term is
\[
\frac{\Re(w^2)}2\sum_{c\le L}\frac1c
=
\frac{R^2+O_B(R)}2
\left(2\log R+O_B(1)\right)
=R^2\log R+O_B(R^2).
\]
The tail is again \(O_B(R^2)\) in absolute value.
This proves \eqref{eq:kernel-negative-shift}; evaluation at \(w=-R\)
also supplies the lower bound in
\eqref{eq:sharp-kernel-maximum}.

Now put \(R=r^{-1}\).  Uniformly on \(|z|=r\),
\[
|K_\pm(z)|\le R+B
\]
for a fixed \(B\).  Hence
\[
\log|\mathcal D(z)|
\le2\log M_J(R+B)
=2R^2\log R+O(R^2).
\]
For the lower bound, use the single point \(z=r>0\).  Both arguments
satisfy
\[
-K_\pm(r)=-R-\frac b2+O(R^{-1}),
\]
so \eqref{eq:kernel-negative-shift}, uniformly for the two phases,
gives
\[
\log|\mathcal D(r)|
=2R^2\log R+O(R^2).
\]
This proves \eqref{eq:complementary-branch-growth} independently of
the growth estimate for \(\mathcal C\).
\end{proof}

Recall the holomorphic reciprocal-Gamma factors
\[
\mathcal T
=\frac1{\Gamma(1-h_+)\Gamma(1-h_-)},
\qquad
\mathcal R
=\frac1{\Gamma(h_+)\Gamma(h_-)},
\]
and the identities
\[
G=\mathcal T\mathcal R,
\qquad
\mathcal T=e^{-2\gamma W}\mathcal C\mathcal D.
\]
These are identities of holomorphic functions on the local punctured
disk, including at their zeros.

\begin{theorem}[Sharp growth of the Gamma factors]
\label{thm:gamma-factor-growth}
As \(r\downarrow0\),
\begin{equation}
\label{eq:gamma-factor-maximum-growth}
\begin{aligned}
\log M_{\mathcal T}(r)
&=4r^{-2}\log(1/r)+O(r^{-2}),\\
\log M_{\mathcal R}(r)
&=4r^{-2}\log(1/r)+O(r^{-2}).
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
We first obtain an upper estimate valid at every argument.
Stirling's formula in the right half-plane gives, uniformly for
\(\Re u\ge1/2\) and \(|u|\to\infty\),
\[
\log|\Gamma(u)|
=
\Re\left((u-\tfrac12)\operatorname{Log}u-u\right)
+\frac12\log(2\pi)+O(|u|^{-1}).
\]
Here and below \(\operatorname{Log}\) is principal.
For \(\Re u\le1/2\), use reflection in the form
\[
\frac1{\Gamma(u)}
=\Gamma(1-u)\frac{\sin(\pi u)}{\pi},
\]
so that the Gamma argument on the right lies in the same right
half-plane.  Combining these formulas with
\(|\sin(\pi u)|\le e^{\pi|\Im u|}\) yields an absolute constant \(C\)
such that
\begin{equation}
\label{eq:global-reciprocal-gamma-upper}
\log\left|\frac1{\Gamma(u)}\right|
\le-\Re u\log|u|+C|u|,
\qquad |u|\ge2.
\end{equation}
The classical formulas used here are
\cite[Equations 5.5.3 and 5.11.1]{DLMF}. In the reflected case,
\[
|1-u|=|u|+O(1),
\]
so replacing \(\log|1-u|\) by \(\log|u|\) changes its product with
a coefficient of size \(O(|u|)\) by \(O(1)\).
All remaining terms are \(O(|u|)\).
At reciprocal-Gamma zeros, the upper bound is interpreted with
\(\log0=-\infty\).
The classical formulas used here are
\textup{[3, Equations~5.5.3 and~5.11.1]}.

Uniformly on \(|z|=r\),
\[
|h_\pm(z)|=r^{-2}+O(r^{-1}),
\qquad
|1-h_\pm(z)|=r^{-2}+O(r^{-1}).
\]
Applying \eqref{eq:global-reciprocal-gamma-upper} to each argument,
and using \(-\Re u\le|u|\), proves
\[
\log M_{\mathcal T}(r),\ \log M_{\mathcal R}(r)
\le4r^{-2}\log(1/r)+O(r^{-2}).
\]
The term \(O(r^{-1}\log(1/r))\) arising in this substitution is
absorbed into \(O(r^{-2})\).

For the matching lower bound for \(\mathcal T\), take \(z=r>0\)
and write
\[
H=W(r),\qquad a=A_0(r).
\]
Then \(H=r^{-2}+br^{-1}+O(1)\) is real,
\(a=r+O(r^3)>0\), and \(h_\pm(r)=H\pm ia\).
Reflection and conjugation give
\[
\log|\mathcal T(r)|
=
2\log|\Gamma(H+ia)|
+2\log|\sin(\pi(H+ia))|
-2\log\pi.
\]
Right-half-plane Stirling gives
\[
2\log|\Gamma(H+ia)|
=4r^{-2}\log(1/r)+O(r^{-2}).
\]
Furthermore,
\[
\sinh(\pi a)
\le|\sin(\pi(H+ia))|
\le\cosh(\pi a).
\]
Its logarithm is therefore \(O(\log(1/r))\) in absolute value.
This lower bound remains valid when \(H\) is an integer, since
\(a>0\) prevents a sine zero.  We conclude that
\[
\log|\mathcal T(r)|
=4r^{-2}\log(1/r)+O(r^{-2}).
\]

For \(\mathcal R\), take \(z=ir\).
Because \(A_0\) has real odd Taylor coefficients, \(A_0(ir)\) is purely
imaginary.  Consequently,
\[
\Im h_\pm(ir)=\Im W(ir)=-\frac b r+O(r).
\]
Since \(b>0\), neither phase is an integer for small \(r\).
The arguments
\[
u_\pm=1-h_\pm(ir)
\]
satisfy
\[
\Re u_\pm=r^{-2}+O(1),
\qquad
\Im u_\pm=b/r+O(r).
\]
Thus Stirling applies in a fixed right-half-plane sector and gives,
for each sign,
\[
\log|\Gamma(u_\pm)|
=2r^{-2}\log(1/r)+O(r^{-2}).
\]
Reflection gives
\[
\frac1{\Gamma(h_\pm(ir))}
=\Gamma(u_\pm)\frac{\sin(\pi h_\pm(ir))}{\pi}.
\]
The sine logarithms are \(O(r^{-1})\), since
\(|\Im h_\pm(ir)|=b/r+O(r)\).
It follows that
\[
\log|\mathcal R(ir)|
=4r^{-2}\log(1/r)+O(r^{-2}).
\]
Both lower estimates hold for every sufficiently small \(r\).
Together with the uniform upper bounds, they prove
\eqref{eq:gamma-factor-maximum-growth}.
\end{proof}

The two normalized square-root products each have leading coefficient
\(2\), by Lemmas~\ref{lem:canonical-product-growth} and
\ref{lem:complementary-branch-growth}.  The unsplit positive-target
factor combines both inverse roots and has coefficient \(4\).
The lower bounds above establish this directly; they do not assume
that separate maximum moduli can be multiplied.

\begin{proposition}[Directional cancellation]
\label{prop:directional-gamma-cancellation}
Fix \(\delta>0\), and restrict \(\theta\) to a closed angular set on
which
\[
|\sin(2\theta)|\ge\delta.
\]
For \(z=re^{i\theta}\) and sufficiently small \(r\), the factors
\(\mathcal T,\mathcal R\) are nonzero, and uniformly on this set,
\begin{equation}
\label{eq:directional-gamma-growth}
\begin{aligned}
\log|\mathcal T(re^{i\theta})|
&=4r^{-2}\log(1/r)\cos(2\theta)+O_\delta(r^{-2}),\\
\log|\mathcal R(re^{i\theta})|
&=-4r^{-2}\log(1/r)\cos(2\theta)+O_\delta(r^{-2}).
\end{aligned}
\end{equation}
Their exact sum satisfies the sharper estimate
\begin{equation}
\label{eq:directional-gamma-product}
\log|\mathcal T(z)|+\log|\mathcal R(z)|
=\log|G(z)|
=2\pi r^{-2}|\sin(2\theta)|+O_\delta(r^{-1}).
\end{equation}
Globally,
\begin{equation}
\label{eq:goodspeed-sharp-maximum-error}
\log M_G(r)=2\pi r^{-2}+O(r^{-1}).
\end{equation}
\end{proposition}

\begin{proof}
The angular restriction keeps both \(h_\pm(z)\) and \(1-h_\pm(z)\)
in fixed Stirling sectors
\[
|\arg u|\le\pi-\delta'
\]
for some \(\delta'>0\).  Their imaginary parts are nonzero for small
\(r\), excluding reciprocal-Gamma zeros.  Uniform sectorial Stirling
gives
\[
\log\left|\frac1{\Gamma(u)}\right|
=-\Re u\log|u|+O_{\delta'}(|u|+\log|u|).
\]
Substitute
\[
h_\pm(z)=r^{-2}e^{-2i\theta}+O(r^{-1}),
\qquad
\log|h_\pm(z)|=2\log(1/r)+O(r),
\]
and the corresponding estimates for \(1-h_\pm\).
Summation over the two phases proves
\eqref{eq:directional-gamma-growth}.

For the sharper product estimate, use its defining sine expression,
rather than a truncated Stirling expansion.  On the stated sectors,
\[
|\Im W(z)|\ge\frac{\delta}{2}r^{-2}
\]
for small \(r\), and
\[
\log|\sin(\pi W(z))|
=\pi|\Im W(z)|-\log2+O(e^{-c_\delta/r^2}).
\]
Since \(\sin^2(\pi z)=O(r^2)\), its contribution relative to
\(\sin^2(\pi W(z))\) is exponentially small.  Hence
\[
\log|G(z)|
=
2\pi|\Im W(z)|-\log(4\pi^2)
+O(e^{-c'_\delta/r^2}).
\]
Now
\[
|\Im W(re^{i\theta})|
=r^{-2}|\sin(2\theta)|+O(r^{-1}),
\]
which proves \eqref{eq:directional-gamma-product}.
The logarithms add exactly because
\(G=\mathcal T\mathcal R\) and the factors are nonzero here.

Finally, the upper bound and fixed-ray lower bound in the proof of
Proposition~\ref{prop:goodspeed-extremal-type} give, for every small
\(r\),
\[
2\pi r^{-2}-Cr^{-1}-C
\le\log|G(re^{i\pi/4})|
\le\log M_G(r)
\le2\pi r^{-2}+Cr^{-1}+C.
\]
This proves \eqref{eq:goodspeed-sharp-maximum-error}.
\end{proof}

The two-sided sectorial estimates are not asserted across the real
phase directions, near which zeros of the individual Gamma factors
accumulate.  Their global upper bounds remain valid there.
Equations~\eqref{eq:directional-gamma-growth} show why the separate
maximum-modulus growth rates cannot be added: the leading directional
terms have opposite signs.

This analytic cancellation is consistent with, but distinct from,
the divisor cancellation of Section~\ref{sec:divisor-completion}. At a late quasi-index \(c\),
the canonical pair contributes \(2/c+O(c^{-3/2})\), the other
positive-target pair contributes \(2/c+O(c^{-3/2})\), and the four
negative-target branches contribute \(-4/c+O(c^{-2})\).
The complementary divisor therefore supplies
\[
\sum_{\substack{\mathcal E(t)=0\\
                1/R\le|t|<\varepsilon}}
m_{\mathcal E}(t)t^2
=-4\log R+O(1),
\]
as proved in \eqref{eq:goodspeed-complement-moment}.
These moment statements describe zero locations.  The canonical-product
growth laws also depend on normalization, and zero-free exponential
factors can alter directional growth without altering any zero.
In particular, the factor \(e^{-2\gamma W}\) has logarithmic modulus
\(O(r^{-2})\) and does not itself remove a
\(r^{-2}\log(1/r)\) term.  Finite quadratic type of the complete
function is established by the explicit sine estimates above;
second-moment cancellation alone is not used as a sufficient condition.

We finish by examining continuation beyond the local phase domain.
Write
\[
h_0=\frac{\operatorname{arsinh}(1)}{\pi},
\qquad
z_*=1-ih_0,
\qquad
\mathcal B=\{k\pm ih_0:k\in\mathbb Z\}.
\]
The regular domain of the Goodspeed function is
\[
\Omega_G=\mathbb C\setminus\{0,-1,-2,\ldots\}.
\]

\begin{theorem}[Monodromy of the local Gamma factors]
\label{thm:gamma-factor-monodromy}
Choose a sufficiently small positive base point \(x_0\) in the initial
phase neighbourhood, and
\[
0<\eta<\min(h_0/2,1/4).
\]
Let the based loop \(\Lambda\) follow the real segment from \(x_0\)
to \(1\), then the vertical segment to \(z_*+i\eta\), traverse
\(|z-z_*|=\eta\) once counterclockwise, and return along the reversed
stem.  This loop lies in \(\Omega_G\setminus\mathcal B\).

Analytic continuation around \(\Lambda\) transforms the initial germs
by
\begin{equation}
\label{eq:phase-monodromy}
A_0^\Lambda=i-A_0,
\qquad
h_+^\Lambda=h_--1,
\qquad
h_-^\Lambda=h_++1.
\end{equation}
The corresponding Gamma factors satisfy
\begin{equation}
\label{eq:gamma-factor-monodromy}
\mathcal T^\Lambda
=\mathcal T\,\frac{h_+}{h_--1},
\qquad
\mathcal R^\Lambda
=\mathcal R\,\frac{h_--1}{h_+}.
\end{equation}
The multiplier formulas are meromorphic identities, with their
apparent poles removed by the reciprocal-Gamma factors.
Both transformations are nontrivial, while
\[
(\mathcal T\mathcal R)^\Lambda
=\mathcal T\mathcal R=G.
\]
Consequently, these particular local Gamma factors do not separately
extend to globally single-valued holomorphic functions on
\(\Omega_G\) agreeing with their initial germs.
\end{theorem}

\begin{proof}
The solutions of \(\sin(\pi z)=\pm i\) are precisely
\(\mathcal B\).  Indeed, writing \(z=x+iy\), the vanishing real part
forces \(\sin(\pi x)=0\), and the imaginary part then forces
\(y=\pm h_0\).  At the chosen point,
\[
\sin(\pi z_*)=i,
\qquad
\pi\cos(\pi z_*)=-\pi\sqrt2\ne0.
\]
Thus the inner function meets the inverse-hyperbolic-sine branch value
transversally.

The stem fixes which inverse branch reaches this point.
Along its real segment, \(\pi A_0(x)\) is the real value
\(\operatorname{arsinh}(\sin\pi x)\), returning to zero at \(x=1\).
Along \(z=1-iy\), \(0\le y<h_0\),
\[
\pi A_0(1-iy)
=i\arcsin(\sinh\pi y),
\]
where the real inverse sine lies in \([0,\pi/2)\).
This branch approaches \(i\pi/2\) as \(z\to z_*\) along the stem.
The chosen circle encloses no other point of \(\mathcal B\), and the
whole loop has positive real part, so it encounters no pole of \(W\).

Near \(z_*\), write
\[
\pi A_0=i\pi/2+q.
\]
The defining equation becomes
\[
\sin(\pi z)=i\cosh q
=i+\frac i2q^2+O(q^4).
\]
Since \(\sin(\pi z)-i\) has a simple zero at \(z_*\), this is genuine
square-root branching.  One circuit changes \(q\) to \(-q\), giving
\[
\pi A_0\longmapsto i\pi-\pi A_0.
\]
The identity
\(\sinh(\pi(i-A))=\sinh(\pi A)\) propagates this branch relation back
along the fixed stem.  Thus \(A_0^\Lambda=i-A_0\).
Since \(W\) is single-valued on \(\Omega_G\), the two phase
transformations in \eqref{eq:phase-monodromy} follow directly.

Substitution into the continued reciprocal-Gamma expressions gives
\[
\mathcal T^\Lambda
=\frac1{\Gamma(2-h_-)\Gamma(-h_+)},
\qquad
\mathcal R^\Lambda
=\frac1{\Gamma(h_--1)\Gamma(h_++1)}.
\]
The recurrence formula yields
\[
\Gamma(2-h_-)=(1-h_-)\Gamma(1-h_-),
\qquad
\Gamma(1-h_+)=-h_+\Gamma(-h_+),
\]
and
\[
\Gamma(h_-)=(h_--1)\Gamma(h_--1),
\qquad
\Gamma(h_++1)=h_+\Gamma(h_+).
\]
These identities prove \eqref{eq:gamma-factor-monodromy}, including
both signs. The recurrence is \cite[Equation 5.5.1]{DLMF}.

Reciprocal Gamma is entire, so integer phase values along the stem
cause no singularity in the continued factors.  In the multiplier
description, the possible pole at \(h_-=1\) is cancelled by the
corresponding zero of \(\mathcal T\), and the possible pole at
\(h_+=0\) is cancelled by the corresponding zero of \(\mathcal R\).
Thus the formulas represent the holomorphic continuations, not
additional poles.

The first multiplier is genuinely nontrivial.  In the original local
germs,
\[
\frac{h_+}{h_--1}-1
=
\frac{1+2iA_0}{h_--1}
=z^2+O(z^3).
\]
It is therefore not identically one, even though it tends to one at
the puncture.  At the sufficiently small positive base point the
initial Gamma factors and the denominators are nonzero, so the
returned germs differ from the original ones.  The reciprocal
multiplier is likewise nontrivial.

The two multipliers cancel.  Hence their product returns to \(G\),
as is also required by its globally single-valued defining formula
on \(\Omega_G\).  A globally single-valued holomorphic extension of
either individual local factor would have to return to the same
germ around every such loop.  The computed transformation rules this
out.
\end{proof}

This obstruction concerns the specified Gamma factors, rather than
all possible factorizations of \(G\).
The normalized coordinates \(K_\pm\) also require separate continuation
data: one must continue their phases and then lift the square roots.
Odd-order zeros of a continued phase can introduce further
square-root branching.  The phase transformations above do not
determine the signs of these lifted roots or the resulting
continuation of \(\mathcal C\) and \(\mathcal D\).  No particular
monodromy formula or global descent for those products is asserted.
Their local construction on the full punctured disk remains unchanged.

The integer product defining \(J\), and its pullback by the normalized
phase roots, retain the canonical TUCKE quasi-index \(c\).
The results establish analytic divisor identities and a distinguished
local normalization.  They supply no multiplicative relation among
the indices \(c\), no Euler product over rational primes, and no
prime-counting asymptotic.

Three questions remain.

\begin{enumerate}
\item
Can a residual normalization on a suitable covering domain be made
compatible with the explicit phase monodromy, and which normalized
combinations descend to larger single-valued domains?

\item
What are the two-tail completions attaining quadratic type \(2\pi\),
and which can simultaneously attain the minimum additional density
under further specified symmetry or normalization conditions?

\item
Does the TUCKE-indexed product admit an intrinsic arithmetic
interpretation beyond its established phase and divisor identities?
\end{enumerate}

The local factors have explicit divisors and sharp growth laws, while
their complete product exhibits both finite quadratic type and
single-valued continuation.  Any extension of the local normalization
to a broader analytic structure must account for the complementary
divisor and the continuation law, as well as the prescribed canonical
tail.

\section*{AI Declaration}

OpenAI's ChatGPT, including its Work Mode, was used extensively in the mathematical research and preparation of this article. AI assistance contributed substantially to the investigation of canonical-product constructions, normalized inverse-phase coordinates, prescribed-divisor growth obstructions, second-moment cancellation, extremal divisor completions, and the monodromy of the associated Gamma factors. Its contributions included the formulation and testing of conjectures, development and examination of proof strategies, mathematical calculations, and the drafting and revision of proofs and exposition.

The author directed and refined the research questions, evaluated and revised the resulting mathematical arguments, and selected the material presented in the manuscript. The author retains responsibility for the correctness of the mathematical statements, proofs, calculations, references, and final presentation. AI-generated arguments and calculations are not regarded as independently verified solely by virtue of their generation.


\begin{thebibliography}{9}

\bibitem{Agno2011}
Agno (MathOverflow username),
\emph{Wilson's theorem and the Zeta function},
MathOverflow, question 72255, 6 August 2011,
\url{https://mathoverflow.net/questions/72255}.

\bibitem{Conway}
J.~B.~Conway,
\emph{Functions of One Complex Variable I},
second edition,
Graduate Texts in Mathematics, vol.~11,
Springer-Verlag, New York, 1978.

\bibitem{Guninski2013}
G.~Guninski (MathOverflow username joro),
\emph{Are the twin primes the only positive double zeros of this real function?},
MathOverflow, question 141666, 9 September 2013,
with an addition dated 14 September 2014, \\
\url{https://mathoverflow.net/questions/141666}.

\bibitem{Guninski2023} G. Guninski, S. Guninski, 
\emph{Note: simple real function with zeros greater than
one the primes}, version 1.3, 6 February 2023
(initial revision 28 January 2023),
\url{https://www.researchgate.net/publication/367520640}.

\bibitem{HambletonGoodspeed}
S. A. Hambleton,
\emph{The Goodspeed Function: Classification, Left-Tail Geometry, and Arithmetic Nodal Waves},
preprint, 2026. \url{https://hexagonmath.org/2611.00970v1}. 

\bibitem{DLMF}
National Institute of Standards and Technology,
\emph{NIST Digital Library of Mathematical Functions},
Chapter 5, Sections 5.5, 5.8, and 5.11;
Chapter 25, Section 25.11.
\url{https://dlmf.nist.gov/}.


\end{thebibliography}
\end{document}